\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=28mm]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An effective chamber of strange duality},pdfauthor={Bob Smith}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}

\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\Coh}{Coh}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\RHom}{RHom}
\DeclareMathOperator{\RGamma}{R\Gamma}

\DeclareMathOperator{\coker}{coker}

\newcommand{\SD}{\operatorname{SD}}

\title{An effective chamber of strange duality}
\author{Bob Smith}
\date{November 27, 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove strange duality on the projective plane in an explicit chamber
of positive ranks. We also determine the nef and ample thresholds of
determinant line bundles on the full moduli spaces of one-dimensional
sheaves on del Pezzo surfaces of degree one.
\end{abstract}

\section{Introduction}

Strange duality compares spaces of generalized theta functions on
moduli spaces of sheaves. Le Potier's exposition \cite{LePotier} starts
with the curve dualities of Beauville and
Beauville--Narasimhan--Ramanan, and develops a surface construction
using the determinant of cohomology. Danila \cite{Danila} traces the
plane conjecture to Le Potier's December 1996 lecture at Luminy.
On surfaces, positive-rank sheaves, Hilbert schemes of points and pure
one-dimensional sheaves lead to different numerical ranges of the
problem. We study two positive-rank classes on the projective plane
and determinant positivity on del Pezzo surfaces of degree one.

\subsection{The determinant map and earlier results}

Let $X$ be a smooth complex projective surface with an ample divisor
$H$. Write $K(X)$ for the Grothendieck group of coherent sheaves and
$M_H(v)$ for the coarse moduli space of $H$-Gieseker-semistable sheaves
of numerical class $v$. Positive-rank sheaves in this notation are
torsion-free; sheaves of rank zero and dimension one are pure. The
Euler characteristic and the Ext pairing are
\[
 \chi(E)=\sum_i(-1)^i\dim H^i(X,E),\qquad
 \chi(E,F)=\sum_i(-1)^i\dim\Ext^i_X(E,F).
\]
Strange-duality orthogonality means $\chi(v\otimes w)=0$, with the
product taken in $K(X)$. For a family $\mathcal E$ on $X\times S$,
let $p_S$ and $p_X$ be the projections to $S$ and $X$. The associated
inverse determinant of cohomology is
\[
 \lambda_w(\mathcal E)
 =\bigl(\det Rp_{S*}(\mathcal E\otimes^{\mathbf L}p_X^*w)\bigr)^{-1}.
\]
When this line descends, we denote it by $\Theta_w$ on $M_H(v)$.
Suppose the inverse determinant on the product of the two moduli
spaces descends as $\Theta_w\boxtimes\Theta_v$ and the tensor-product
cohomology has amplitude $[0,1]$. Orthogonality makes a local
representative a map of vector bundles of equal rank. Its determinant
gives a section $\vartheta_{v,w}$ and hence
\begin{equation}\label{eq:sd-definition}
 \SD_{v,w}:H^0(M_H(v),\Theta_w)^\vee
                 \longrightarrow H^0(M_H(w),\Theta_v).
\end{equation}
This is Le Potier's construction in \cite[\S1.3]{LePotier}.
The problem is to determine when this canonical map is an isomorphism.

Numerical classes are written as $(\rk,c_1,\chi)$. On the plane
$H=c_1(\mathcal O_{\mathbf P^2}(1))$. Dr\'ezet and Le Potier
\cite{DrezetLePotier} established the existence theory of stable plane
bundles and the irreducibility of the complete semistable moduli spaces.
Exceptional bundles determine the boundary of this existence region.
This structure underlies both the use of resolutions by exceptional
bundles and the passage from a dense presentation locus to the whole
moduli space.

Early effective cases of the plane duality were obtained by Danila.
In \cite{Danila2000}, she proved duality between rank-two sheaves with
$c_1=0$, $2\le c_2=n\le19$ and pure one-dimensional sheaves of degree one
and Euler characteristic zero. The latter moduli space is the dual
projective plane: its points represent $\mathcal O_\ell(-1)$ for lines
$\ell\subset\mathbf P^2$. The determinant section records jumping
lines, linking duality to the Barth morphism. Danila's subsequent work
\cite{Danila} proves duality for $2\le n\le5$ and support degrees
$d=1,2,3$, using calculations on Hilbert schemes of points. These
results combine explicit theta sections with computations of their
spaces of global sections.

Abe \cite{Abe} proved strange duality when one plane moduli space has
height zero, the boundary determined by exceptional bundles.
Yuan studied determinant bundles on moduli of pure sheaves on rational
surfaces in \cite{YuanDeterminant}, including their support morphisms,
ample twists and spaces of sections in low-genus situations.
His higher-rank results \cite{Yuan} include the pairing of rank-two
sheaves with $c_1=0$, $c_2\ge3$ and pure sheaves of class $(0,4H,0)$
on the plane. Quiver methods give the broader statement of
\cite{YuanQuiver}: for the pair
\[
 (r,0,r-n),\qquad (0,dH,0),\qquad n\ge r>0,\quad d>0,
\]
strange duality is injective, and it is an isomorphism if $n=r$,
$n=r+1$, or $d\le3$. Here the dimension-one moduli space remains
one of the two factors throughout the stated range.

A different method uses Quot schemes. Bertram--Goller--Johnson
\cite{BGJ} relate strange duality on del Pezzo surfaces to Quot schemes
and multiple-point formulas. Kernels and quotients provide pairs of
sheaves at which the determinant tensor can be evaluated, making
finite Quot schemes a source of rank estimates. Goller--Lin
\cite[Theorem 1.6]{GollerLin} use Gaeta resolutions to prove injectivity
when one class is $(1,0,1-\ell)$ and the other is $(r,L,r\ell)$,
with $\ell\ge1$, $r\ge2$ and $L$ satisfying their explicit sufficient positivity
conditions. The version cited here treats the plane and specified
two-step blowups of Hirzebruch surfaces with their prescribed polarizations.
Its rank-one factor is the
Hilbert scheme of $\ell$ points.

The linear-algebra approach begins with Beilinson's description of
coherent sheaves on projective space \cite{Beilinson}.
Schofield--Van den Bergh \cite{SchofieldVdB} prove that determinantal
semi-invariants span the semi-invariant spaces of an acyclic quiver
in characteristic zero. Maiorana \cite{Maiorana} identifies suitable
Gieseker-semistable sheaf stacks with semistable quiver stacks.
For strange duality these descriptions lead to three further tasks:
compare determinant coefficients after imposing the relations,
identify global sections on the complete moduli spaces, and identify
the resulting pairing with the determinant of tensor-product
cohomology. The proof below carries out these tasks for the following
positive-rank chamber.

\subsection{The plane theorem}

\begin{theorem}\label{thm:mutation}
Let $n,s,r,d$ be integers satisfying
\begin{equation}\label{eq:mutation-main-chamber}
 n>s\ge1,\qquad r\ge\max\{2,s\},\qquad
 \frac{rn}{s}\in\mathbb Z,\qquad
 d>\frac rs(n-s)n.
\end{equation}
Set
\[
 \rho=(s,0,s-n),\qquad
 \sigma=\left(r,dH,\frac{rn}{s}\right),\qquad
 M_\rho=M_H(\rho),\quad M_\sigma=M_H(\sigma).
\]
The determinant lines descend to the complete Gieseker moduli spaces,
and the canonical map
\begin{equation}\label{eq:main-sd}
 \SD_{\rho,\sigma}:
 H^0(M_\rho,\Theta_\sigma)^\vee
                 \longrightarrow H^0(M_\sigma,\Theta_\rho)
\end{equation}
is an isomorphism between nonzero spaces.
\end{theorem}

Both ranks may exceed one, and the statement includes nonprimitive
classes and strictly semistable points. For example,
\[
 \rho=(2,0,-1),\qquad \sigma=(2,4H,3)
\]
have second Chern classes $3$ and $13$. The determinant for this pair
has an integral specialization of value $2$, before and after the
change of exceptional collection; the matrices and the determinant
calculations are given in Section~\ref{subsec:added-certificate} and
Appendix~\ref{app:castled-certificate}.

The numerical location relative to the height-zero case can be made
explicit. For a positive-rank plane class put
$\mu=c_1H/\rk$ and $\Delta=\mu^2/2-\ch_2/\rk$.
The Dr\'ezet--Le Potier boundary is
\[
 \delta(\mu)=\sup_{\substack{\alpha\text{ exceptional slope}\\
                             |\mu-\alpha|<3}}
 \left\{1-\frac32|\mu-\alpha|+\frac12|\mu-\alpha|^2
                                      -\Delta_\alpha\right\},
\]
where $\Delta_\alpha$ is the discriminant of the exceptional bundle
of slope $\alpha$; height zero means $\Delta=\delta(\mu)$
\cite[\S2.3]{CHW}. For $0\le t\le3$ one has
$1-3t/2+t^2/2\le1$, and $\Delta_\alpha\ge0$, so $\delta(\mu)\le1$.
In Theorem~\ref{thm:mutation}, $\Delta(\rho)=n/s>1$ and
$\Delta(\sigma)>2$, the latter estimate being proved in
Section~\ref{sec:mutation}. Both classes lie above this boundary.

We first establish a symmetric determinant comparison and prove the
subrange $d>(r/s)(n-s)(n+1)$ in
Theorem~\ref{thm:plane}. The first exceptional mutation then gives a
rectangular comparison and the stronger inequality
\eqref{eq:mutation-main-chamber}. The relation algebras are treated
with their generated ideals. A restriction theorem for derived
$\Theta$-strata identifies their character spaces with sections on
$M_\rho$. A boundary estimate for complete prioritary families gives
an injective pullback from $M_\sigma$ to the Gaeta presentation space.
The universal determinant identifies the canonical tensor under both
maps, proving \eqref{eq:main-sd}.

\subsection{Determinant positivity}

Positivity of determinant bundles supplies another part of the surface
problem. The Bayer--Macr\`i positivity lemma \cite{BayerMacri} produces
nef numerical classes from families of Bridgeland-semistable objects.
Bertram--Martinez \cite{BertramMartinez} relate changes of polarization
to wall crossing and give a uniform large-volume description for pure
one-dimensional sheaves. For the plane, Woolf \cite{Woolf} determines
nef cones and many effective cones of moduli spaces of torsion sheaves.
The support-determinant identity and the ample twists used below are
those of \cite[Propositions 3.0.3--3.0.4]{YuanDeterminant}.
We combine these tools with an integral wall bound and explicit
families on a del Pezzo surface of degree one.

Let $X$ be such a surface, put $A=-K_X$, and for an integer $k\ge1$ set
\[
 N_k=M_A(0,kA,0),\qquad h:N_k\longrightarrow|kA|,
 \qquad P=h^*\mathcal O_{|kA|}(1).
\]
The morphism $h$ records the support with its multiplicities. Let
$\mathcal F$ be the universal family on the sheaf stack, and let $p$
be projection from its product with $X$ to that stack. The inverse
cohomology determinant $\Theta=(\det Rp_*\mathcal F)^{-1}$ descends
to $N_k$.

\begin{theorem}\label{thm:sharp-positivity}
For $k\ge1$, put $\nu_k=1+\binom{\lceil k/2\rceil}{2}$.
For every integer $r>0$ and every integer $n$, on $N_k$ one has
\[
 \Theta^r\otimes P^n\text{ nef}\quad\Longleftrightarrow\quad
       n\ge r\nu_k,
 \qquad
 \Theta^r\otimes P^n\text{ ample}\quad\Longleftrightarrow\quad
       n>r\nu_k.
\]
\end{theorem}

The proof includes reducible and nonreduced supports. The stability
inequality bounds each wall by
$\lceil k/2\rceil-1/2$. Two families, according to the parity of $k$,
give curves on which $\deg P=1$ and $\deg\Theta=-\nu_k$, proving
sharpness. Section~\ref{sec:positivity} also gives a sufficient
discriminant bound for determinant positivity on any smooth complex
projective surface, followed by the sharper degree-one calculation.

Recent work on K3 surfaces illustrates a further role for positivity.
Zhang--Zhao \cite{ZhangZhao} give counterexamples to the
Marian--Oprea zero-or-isomorphism formulation and propose a refinement
requiring both theta bundles to be big and nef; they also discuss
ampleness as a sufficient positivity hypothesis for that refinement.
Their examples concern K3 moduli spaces. In the present paper,
Theorem~\ref{thm:mutation} proves a canonical duality on the plane,
while Theorem~\ref{thm:sharp-positivity} computes the exact positivity
range for the displayed determinant bundles in degree one.

\subsection{Conventions}

All schemes and stacks are over $\mathbb C$. For a sheaf $F$ of positive
rank on the plane, $p_F(t)=\chi(F(t))/\rk(F)$; polynomial inequalities
mean inequalities for all sufficiently large real $t$. For a
Harder--Narasimhan filtration, $p_{\min}$ and $p_{\max}$ denote the
smallest and largest reduced polynomials of its positive-rank factors.
Torsion factors are placed first. The symbol $\ch_2$ denotes the degree
of the second Chern character in numerical calculations on a surface.
An extension closure $\langle\cdot\rangle_{\rm ext}$ is the smallest
full subcategory containing the specified objects and closed under
extensions.

For an algebraic group acting on an affine scheme, character spaces
use covariant functions $f(gx)=\chi_\theta(g)f(x)$.
Every relation or determinantal ideal is generated by the displayed
entries or minors. Derived zero loci are represented by their entire
Koszul complexes. We state the forms of the determinant spanning,
Borel--Weil--Bott, moduli-stack and derived-restriction theorems used
below, together with their hypotheses in each application.

\section{The universal determinant}
\label{sec:algebra}

This section proves the algebraic comparison used in Theorem~\ref{thm:plane}.
It is useful to keep its hypotheses slightly more general. Let
\begin{equation}
 n,k,a,b,c\in\mathbb Z_{>0},\qquad an=bn+ck.
 \label{eq:algebra-balance}
\end{equation}
Choose vector spaces $A,B,C$ of dimensions $a,b,c$, and a three-dimensional
space $V$ with basis $x_0,x_1,x_2$. Put
\[
 \mathcal P=
 \Hom(A,B)\otimes V\ \oplus\
 \Hom(A,C)\otimes\Sym^2V.
\]
Write a point as $(M,Q)$, with coefficients $M_i$ and $Q_{ij}$ for $i\le j$.
The group
\[
 G=(\GL(A)\times\GL(B)\times\GL(C))\ltimes U,
 \qquad U=\Hom(B,C)\otimes V,
\]
acts by changes of bases and by $(M,Q)\mapsto(M,Q+uM)$. Throughout this
section a character space uses the covariance convention
$f(gz)=\chi(g)f(z)$. Thus the ordinary representation on functions is the
inverse character. Define
\begin{equation}
 \mathscr G=\left\{f\in\mathbb C[\mathcal P]^U:
 f(g\cdot(M,Q))=
 (\det g_A)^{-n}(\det g_B)^n(\det g_C)^k f(M,Q)\right\}.
 \label{eq:gaeta-covariance}
\end{equation}
In this display the equation for $g$ refers to the reductive factor.
The central scalars give degrees $bn$ and $ck$ in $M$ and $Q$, respectively,
so this vector space is finite-dimensional.

Let $E_0,E_1,E_2$ have dimensions $n,n,k$. Introduce maps
$X_j:E_0\to E_1$ and $Z_{ij}=Z_{ji}:E_0\to E_2$. The structured matrix is
\[
 \Gamma(X,Z)=
 \begin{pmatrix}
 X_0&X_1&X_2\\
 Z_{00}&Z_{01}&Z_{02}\\
 Z_{01}&Z_{11}&Z_{12}\\
 Z_{02}&Z_{12}&Z_{22}
 \end{pmatrix}:
 E_0^{\oplus3}\longrightarrow E_1\oplus E_2^{\oplus3}.
\]
The two rings needed here are
\begin{align*}
 R_\Gamma&=
 \mathbb C[X_j,Z_{ij}=Z_{ji}]/I_{n+1}(\Gamma),\\
 \mathcal B&=
 \mathbb C[X_0,X_1,X_2,Y_0,Y_1,Y_2]
 /(Y_iX_j-Y_jX_i\mid i<j),
\end{align*}
where $Y_i:E_1\to E_2$. Matrix ideals mean the ideals generated by all the
specified entries or minors. Both rings carry the natural action of
$H=\GL(E_0)\times\GL(E_1)\times\GL(E_2)$. Set
$\theta=(-a,b,c)$ and write $R_\theta$ for the corresponding covariance space.
Equation~\eqref{eq:algebra-balance} is exactly the condition that the common
scalar subgroup acts trivially.

There is a ring map
\begin{equation}
 \varphi:R_\Gamma\longrightarrow\mathcal B,
 \qquad X_j\longmapsto X_j,\quad Z_{ij}\longmapsto Y_iX_j.
 \label{eq:actual-substitution}
\end{equation}
It is well-defined: the relations make the lower blocks symmetric, and the
resulting matrix factors through $E_1$.
The universal evaluation matrix is
\begin{equation}
 \mathcal D(M,Q;X,Z)=
 \begin{pmatrix}
 \sum_j M_j\otimes X_j\\[2pt]
 \sum_{i\le j}Q_{ij}\otimes Z_{ij}
 \end{pmatrix}:
 A\otimes E_0\longrightarrow
 (B\otimes E_1)\oplus(C\otimes E_2).
 \label{eq:universal-evaluation}
\end{equation}
It is square by~\eqref{eq:algebra-balance}. The coefficients of the quadratic
monomials are chosen so that the second row is their ordinary evaluation;
equivalently one can use the natural contraction of $\Sym^2V$ and its dual.

\begin{proposition}
\label{prop:algebra-duality}
For the positive integers in~\eqref{eq:algebra-balance}, the polynomial
$\det\mathcal D$ induces a perfect pairing, and the substitution
\eqref{eq:actual-substitution} induces an isomorphism:
\[
 \mathscr G\simeq (R_\Gamma)_\theta^\vee,
 \qquad
 \varphi_\theta:(R_\Gamma)_\theta\xrightarrow{\sim}\mathcal B_\theta.
\]
The first isomorphism is the coefficient map of the displayed determinant.
The character spaces are taken in the displayed quotient rings.
\end{proposition}

\subsection{A free determinant pairing}

We first replace $\Sym^2V$ by an arbitrary finite-dimensional arrow-label
space $W$ and omit $U$. On the other side use the dual label spaces $V^*,W^*$.
Thus the two affine spaces are
\begin{align*}
 P_{\mathrm{free}}&=(\Hom(A,B)\otimes V)
 \oplus(\Hom(A,C)\otimes W),\\
 T_{\mathrm{free}}&=(\Hom(E_0,E_1)\otimes V^*)
 \oplus(\Hom(E_0,E_2)\otimes W^*).
\end{align*}
Contraction of the labels gives the square matrix
\[
 \begin{pmatrix}
 \sum_j M_j\otimes X_j\\
 \sum_\alpha Q_\alpha\otimes Z_\alpha
 \end{pmatrix}.
\]
Its determinant has characters $(-n,n,k)$ and $(-a,b,c)$ on the two
sets of vertices. Let $F$ and $S$ be the corresponding finite-dimensional
spaces of semi-invariant functions.

\begin{lemma}
\label{lem:free-determinant}
This determinant belongs to $F\otimes S$ and its two coefficient maps
$F^\vee\to S$ and $S^\vee\to F$ are isomorphisms. The pairing is natural
under linear maps of the arrow-label spaces.
\end{lemma}

\begin{proof}
The free star quiver has arrows from vertex $0$ to vertices $1$ and $2$.
The determinantal spanning theorem of Schofield--Van den Bergh
\cite[Theorem 2.3]{SchofieldVdB} says that all its semi-invariants are
spanned by determinants of matrices of paths. We spell out why precisely the
displayed matrix suffices for the present weight.

Let such a path matrix have $p_i$ source copies and $q_i$ target copies at
vertex $i$. Its covariance on the first affine space is
$\prod_i\det(g_i)^{q_i-p_i}$. The required character gives
\[
 p_0=q_0+n,\qquad q_1=p_1+n,\qquad q_2=p_2+k.
\]
The diagonal blocks consist of scalar multiples of the identity path.
On the dense set on which each of these scalar matrices has maximal rank,
scalar changes of rows and columns cancel $q_0,p_1,p_2$ matching copies.
What remains has $n$ source copies at vertex $0$, $n$ target copies at
vertex $1$ and $k$ target copies at vertex $2$. The only remaining paths
are arrows: this quiver has no paths of length two. Cancellation therefore
leaves exactly the displayed type of evaluation matrix, up to a nonzero
scalar factor. In particular its determinant lies in the span of evaluations
of the universal tensor in the second variables.

This reasoning also covers singular choices of the scalar blocks. For fixed
copy numbers the determinant is polynomial in all path-matrix coefficients.
The inverse image of the finite-dimensional linear span in question is a
closed subset of the coefficient space and contains the dense set just
considered. It is therefore the whole coefficient space. We conclude that
the map $S^\vee\to F$ is surjective. Apply the same argument to the free star
of dimensions $(n,n,k)$ and character $(-a,b,c)$. Cancellation now leaves
$a,b,c$ copies, so $F^\vee\to S$ is also surjective. These two maps are the
two coefficient maps of one tensor and have the same rank. They are thus
both isomorphisms.

Finally, evaluation is contraction of dual label spaces. Applying a linear
map to a label space and its transpose to the other side preserves the
displayed matrix. This proves naturality, including for a quotient of one
label space and the corresponding inclusion on the other side.
\end{proof}

\subsection{The unipotent radical and the rank ideal}

Temporarily let $V_1,V_2$ be independent three-dimensional spaces and use
nine independent quadratic labels. Put
\[
 \widetilde{\mathcal P}=
 (\Hom(A,B)\otimes V_2)
 \oplus(\Hom(A,C)\otimes V_1\otimes V_2).
\]
Write $D=C\otimes V_1$ and $W_0=A\otimes V_2^*$. Then
\[
 \widetilde{\mathcal P}=\Hom(W_0,B\oplus D),
 \qquad U=\Hom(B,D),
\]
where $U$ acts by the lower block shear and is the full unipotent radical
of the indicated two-block parabolic.
Let $\widetilde{\mathscr G}$ be its invariants of the original vertex character.

For a partition $\lambda$, write $|\lambda|$ for its size,
$\ell(\lambda)$ for its length, $\lambda'$ for its conjugate, and
$(p^q)$ for the rectangle with $q$ parts equal to $p$.
The notation $\mathbf S_\lambda E$ denotes the Schur functor of $E$.
We use the Schur and highest-weight rules over $\mathbb C$
\cite{FultonHarris}. Cauchy decomposition gives
\[
 \mathbb C[\widetilde{\mathcal P}]
 =\bigoplus_\lambda
 \mathbf S_\lambda(W_0)\otimes\mathbf S_\lambda(B\oplus D)^*.
\]
The $U$-invariant part of the second factor is
\[
 \mathbf S_{(\lambda_1,\ldots,\lambda_b)}B^*
 \otimes
 \mathbf S_{(\lambda_{b+1},\ldots)}D^*.
\]
This branching assertion follows from the unique
highest-weight line. The maximal unipotents of the two Levi blocks together
with $U$ generate the appropriate maximal unipotent of the full group. Taking
its invariants in the irreducible representation gives one line. Since the
Levi is reductive, its representation on the $U$-invariants is completely
reducible; each irreducible summand would contribute a highest-weight line.
There is exactly one summand, and its two highest weights are the restrictions
of the full highest weight. This is the displayed expression, with the
dual convention fixed by the action on functions.

Extracting $\det(B^*)^n$ forces
\[
 \lambda=(n^b,\tau),\qquad \tau_1\le n.
\]
Here $b\ge1$ is used. Extraction of $\det(C^*)^k$ gives $|\tau|=ck$;
extraction of $\det(A)^n$ is compatible because $|\lambda|=an$.
For partitions $\alpha,\beta,\gamma$ of the same integer $m$, set
\[
 g(\alpha,\beta,\gamma)
 =\dim\Hom_{\mathfrak S_m}([\gamma],[\alpha]\otimes[\beta]),
\]
where $[\lambda]$ is the irreducible symmetric-group representation
indexed by $\lambda$. With fixed
one-dimensional vertex determinant factors suppressed, we have
\begin{equation}
\begin{split}
 \widetilde{\mathscr G}\simeq
 \bigoplus_{\substack{|\tau|=ck\\\tau_1\le n}}
 &\left(\bigoplus_\omega
 g(\tau,(k^c),\omega)\,\mathbf S_\omega V_1^*\right)\\[-2pt]
 &\otimes
 \left(\bigoplus_\nu
 g((n^b,\tau),(n^a),\nu)\,\mathbf S_\nu V_2^*\right).
\end{split}
\label{eq:parabolic-character}
\end{equation}
As usual, a Schur functor of a vector space of insufficient dimension is zero.

On the auxiliary side allow all nine $Z_{ij}$ to be independent. The matrix
$\Gamma$ is then a generic $(n+3k)\times3n$ matrix. Let $\widetilde S$ be
its polynomial coordinate ring, $I_{\rm rk}=I_{n+1}(\Gamma)$, and
$\widetilde R=\widetilde S/I_{\rm rk}$. The determinantal straightening
theorem gives its Cauchy decomposition with partitions of length at most
$n$; in particular this generic determinantal ring is an integral domain
\cite[Chapter 6]{Weyman}. Write $c_{\alpha,\beta}^{\lambda}$ for the Littlewood--Richardson
coefficient, the multiplicity of $\mathbf S_\lambda$ in
$\mathbf S_\alpha\otimes\mathbf S_\beta$. In restriction to the upper
$n$-dimensional block, extraction of the rectangle $(b^n)$ gives
\[
 c_{(b^n),\mu}^{\lambda}\ne0
 \quad\Longleftrightarrow\quad
 \lambda=(b^n)+\mu,
 \qquad c_{(b^n),\mu}^{(b^n)+\mu}=1.
\]
Indeed, for partitions of length at most $n$ the corresponding tensor
product on an $n$-dimensional space is simply
$\det^b\otimes\mathbf S_\mu$.
Thus the character of the \emph{dual} of the required auxiliary space is
\begin{equation}
\begin{split}
 (\widetilde R_\theta)^\vee\simeq
 \bigoplus_{\substack{|\mu|=ck\\\ell(\mu)\le n}}
 &\left(\bigoplus_\omega
 g(\mu,(c^k),\omega)\,\mathbf S_\omega V_1^*\right)\\[-2pt]
 &\otimes
 \left(\bigoplus_\nu
 g((b^n)+\mu,(a^n),\nu)\,\mathbf S_\nu V_2^*\right).
\end{split}
\label{eq:rank-character}
\end{equation}
The dual reflects the duality of the auxiliary and original arrow labels. Set $\mu=\tau'$. Then
\[
 (n^b,\tau)'=(b^n)+\tau',\qquad
 (k^c)'=(c^k),\qquad (n^a)'=(a^n).
\]
The symmetric-group identity
\[
 g(\alpha',\beta',\gamma)=g(\alpha,\beta,\gamma)
\]
follows by tensoring both of the first two factors by the sign representation.
Consequently \eqref{eq:parabolic-character} and
\eqref{eq:rank-character} agree.

The determinant gives the following coefficient map. On the
nonempty dense open of the generic rank variety where
$X=[X_0\ X_1\ X_2]$ has rank $n$, there are unique maps $Y_i:E_1\to E_2$
such that $Z_{ij}=Y_iX_j$. Under a shear $Q_{ij}\mapsto Q_{ij}+u_iM_j$,
the lower row of the universal evaluation matrix changes by
\[
 \sum_{i,j}(u_iM_j)\otimes(Y_iX_j)
 =\left(\sum_i u_i\otimes Y_i\right)
   \left(\sum_jM_j\otimes X_j\right).
\]
This is an elementary row operation, so its determinant is unchanged.
The generic rank variety is reduced and irreducible. The same polynomial
identity therefore holds on all of it.

By Lemma~\ref{lem:free-determinant}, coefficients of the universal determinant
span $\widetilde S_\theta$. Taking a character for the reductive group $H$
is exact, so their images span $\widetilde R_\theta$ as well. The preceding
row-operation identity puts the other coefficient space in
$\widetilde{\mathscr G}$. We obtain an injection
\[
 (\widetilde R_\theta)^\vee\longrightarrow
 \widetilde{\mathscr G}.
\]
The character computation makes the two dimensions equal. This injection,
which is the coefficient map of the actual determinant, is an isomorphism.

\subsection{The symmetric label quotient}

Identify $V_1$ and $V_2$ with $V$. Multiplication gives the quotient
$V\otimes V\to\Sym^2V$. On the original affine spaces it induces
$\widetilde{\mathcal P}\to\mathcal P$, compatible with the shear action.
Thus functions pulled back from $\mathcal P$ are the functions independent
of the antisymmetric directions. On the auxiliary side the transpose is
the inclusion of symmetric labels, whose ideal is
\[
 I_{\rm sk}=(Z_{ij}-Z_{ji}\mid i<j)\subset\widetilde S.
\]

Under the perfect free pairing of Lemma~\ref{lem:free-determinant}, the
original symmetric function subspace is the annihilator of
$(I_{\rm sk})_\theta$. Apply that lemma also with label space $\Sym^2V$; naturality
identifies its coefficient map with the inclusion of the symmetric
function subspace and the transpose of the auxiliary restriction map.
The previous subsection identifies the full shear-invariant subspace
with the annihilator of $(I_{\rm rk})_\theta$. The required space
$\mathscr G$ is the intersection of these two subspaces.

The dual of an intersection of annihilators in a finite-dimensional
perfect pairing is the quotient by the sum of the two annihilated
subspaces. Reductivity of $H$ now gives
\[
 \mathscr G^\vee\simeq
 \frac{\widetilde S_\theta}
 {(I_{\rm sk})_\theta+(I_{\rm rk})_\theta}
 \simeq
 \left(\frac{\widetilde S}{I_{\rm sk}+I_{\rm rk}}\right)_\theta
 =(R_\Gamma)_\theta.
\]
This proves the first assertion of Proposition~\ref{prop:algebra-duality}.

\subsection{A determinant calculation on the Stiefel open}

We prove a cohomological lemma before applying it to the second comparison.
Let $Q_0$ and $E_1$ have dimension $n$, let $F$ have dimension $m$, and set
$E=E_1\oplus F$. Write a map $A:Q_0\to E$ as $(A_0,A')$, and put
\[
 U_0=\operatorname{Inj}(Q_0,E),\qquad
 P_0=\Hom(Q_0,F),\qquad p:U_0\to P_0.
\]
The group $G_1=\GL(E_1)$ acts on $A_0$ by left multiplication and acts
trivially on $P_0$. Denote by $C_b$ the exact functor extracting covariance
$\det(g_1)^b$. In ordinary function-representation notation it extracts
$\det(E_1^*)^b$.

\begin{lemma}
\label{lem:stiefel}
For $b\in\mathbb Z_{\ge0}$ and any bounded coherent complex $N$ on $P_0$ with trivial
$G_1$-action, the multiplication and pullback map is a quasi-isomorphism
\[
 \det(A_0)^b N\xrightarrow{\sim}
 C_b\RGamma(U_0,p^*N).
\]
It is compatible with additional group actions on $Q_0,F,N$ and with
polynomial spectator variables.
\end{lemma}

\begin{proof}
The map $U_0\to\Gr(n,E)$ is the frame bundle of the tautological subbundle
$S$. It is affine. For a vector bundle $E'$ of rank $\ell$ and an integral dominant weight
$\lambda$ of length $\ell$, rational Schur notation means
\[
 \mathbf S_\lambda E'=(\det E')^{-t}\otimes
                  \mathbf S_{\lambda+(t^\ell)}E'
\]
for any integer $t$ making $\lambda+(t^\ell)$ a partition; determinant
twisting makes the definition independent of $t$. Algebraic Peter--Weyl decomposes its direct image into
rational Schur bundles $\mathbf S_\lambda S^*$, with finite-dimensional
$Q_0$ multiplicity spaces. Here
$\lambda_1\ge\cdots\ge\lambda_n$ ranges over all integer dominant weights.
This follows also from Cauchy decomposition of
square-matrix functions followed by inversion of the determinant.

Let $N_E=n+m$. The Borel--Weil--Bott rule for these conventions sorts
\begin{equation}
 (\lambda_1+N_E-1,\ldots,\lambda_n+m,m-1,\ldots,0),
 \label{eq:bott-sequence}
\end{equation}
then subtracts $(N_E-1,\ldots,0)$
\cite[Proposition A.1]{BorisovCaldararuPerry}. Repeated entries mean that all
cohomology vanishes. Otherwise the output is an irreducible representation
of $E^*$, and the number of inversions is its cohomological degree.

Suppose $m>0$ and the degree is positive. The last $m$ entries in
\eqref{eq:bott-sequence} occupy all integers $0,\ldots,m-1$. Each of its
first $n$ entries must consequently be at least $m$ or at most $-1$.
Let $q_0>0$ be the number of negative entries among them. In decreasing
order the sequence consists of $n-q_0$ large entries, the $m$ fixed tail
entries, and the $q_0$ negative entries. If $\Lambda$ denotes the resulting
highest weight, its $n$th coordinate satisfies
\begin{equation}
 \Lambda_n=-q_0\quad(q_0\le m),\qquad
 \Lambda_n\le-m-1\quad(q_0>m).
 \label{eq:bott-negative-coordinate}
\end{equation}
Indeed, in the first case the $n$th sorted entry is $m-q_0$, from which
one subtracts $m$; in the second it is negative.

The branching rule from $\GL_d$ to its standard $\GL_{d-1}$ block is
$\Lambda_i\ge\mu_i\ge\Lambda_{i+1}$
\cite[Theorem 2.1]{Molev}. Iterating it down to $\GL(E_1^*)$ shows that
every occurring highest weight $\mu$ satisfies $\mu_n\le\Lambda_n$.
The rule applies to rational integer weights by first twisting by a large
determinant power and then untwisting. By
\eqref{eq:bott-negative-coordinate}, the nonnegative rectangle $(b^n)$
cannot occur in positive cohomology. Cohomology on the projective
Grassmannian commutes with direct sums of quasi-coherent sheaves, so the
Peter--Weyl decomposition gives
\[
 C_b H^j(U_0,\mathcal O_{U_0})=0\qquad(j>0,\ b\ge0).
\]

For $m>0$, the complement of $U_0$ in the matrix affine space has
codimension $m+1\ge2$. Hartogs extension on that normal affine space gives
$H^0(U_0,\mathcal O)=\mathbb C[A_0,A']$. The covariance space of exponent
$b\ge0$ on the square block $A_0$ is the line generated by its $b$th
determinant: on invertible matrices this follows by left translation, and
the resulting polynomial identity extends to every matrix. Hence
\[
 C_b H^0(U_0,\mathcal O)=\det(A_0)^b\mathbb C[P_0].
\]
When $m=0$, the open is a general linear group and is affine. Left
translation gives the same assertion directly.

The map $p$ is flat, being the restriction to an open of an affine-space
projection. The affine base has a regular polynomial coordinate ring, so
$N$ has a bounded resolution by finite projective modules. Each such
module is a direct summand of a finite free module. The preceding two
cohomology assertions therefore apply term by term to this resolution,
and multiplication by $\det(A_0)^b$ commutes with all differentials over
the base. Exactness of $C_b$ proves the stated quasi-isomorphism.
This is an assertion about the displayed natural map. If further groups
act, that map is equivariant, and its being a quasi-isomorphism can be
checked after forgetting the extra action. The same proof includes spectators.
\end{proof}

\subsection{Elimination with the whole Koszul complex}

Let $W_0=E_0^{\oplus3}$ and $E=E_1\oplus E_2^{\oplus3}$. For a generic
matrix $T:W_0\to E$, put
\[
 D_n=\Spec\bigl(\mathbb C[T]/I_{n+1}(T)\bigr).
\]
Its incidence resolution is
\[
 Y_n=\operatorname{Tot}\bigl(\Hom(W_0,S)\bigr)
 \longrightarrow D_n,
 \qquad S\subset E\otimes\mathcal O_{\Gr(n,E)}.
\]
The coordinate pullback gives
\begin{equation}
 \mathbb C[D_n]\xrightarrow{\sim}\RGamma(Y_n,\mathcal O_{Y_n}).
 \label{eq:generic-collapse}
\end{equation}
Here the right side is concentrated in degree zero. To recall the calculation,
the projection to the Grassmannian has direct image
\[
 \Sym(W_0\otimes S^*)=
 \bigoplus_{\ell(\lambda)\le n}
 \mathbf S_\lambda W_0\otimes\mathbf S_\lambda S^*.
\]
Nonnegative Borel--Weil--Bott gives $\mathbf S_\lambda E^*$ in degree zero
and no higher cohomology. This is exactly the Cauchy decomposition of the
generic determinantal ring. Coordinate pullback is nonzero on each
summand, as is seen on a product of minors of the required highest weight;
the determinantal straightening theorem identifies its kernel with
$I_{n+1}(T)$. This proves~\eqref{eq:generic-collapse} for coordinate pullback.

The resolution can also be written
\[
 Y_n=[\,U_0\times\Hom(W_0,Q_0)\,/\GL(Q_0)\,],
 \qquad T=AB,
\]
where $U_0=\operatorname{Inj}(Q_0,E)$ and $\dim Q_0=n$. This action is
free, so the displayed quotient is the incidence scheme itself. Split
$A=(A_0,A'_0,A'_1,A'_2)$ according to the four target blocks and write
$B=(B_0,B_1,B_2)$ according to the source blocks.

Let $K_D$ be the Koszul complex of the linear equations identifying the
three pairs of off-diagonal lower blocks of $T$. We put it in nonpositive
cohomological degrees. It is a finite complex of free
$\mathbb C[D_n]$-modules and
\[
 H^0(K_D)=R_\Gamma.
\]
We retain all degrees of this Koszul complex. Pulling it back and using
\eqref{eq:generic-collapse} term by term gives a quasi-isomorphism
\[
 K_D\xrightarrow{\sim}\RGamma(Y_n,K_D|_{Y_n}).
\]
On the frame space its equations are exactly
\[
 A'_iB_j-A'_jB_i=0\qquad(i<j).
\]
In particular they are independent of the square block $A_0$. Write
$K_{\mathrm{rel}}$ for their entire Koszul complex on the affine space of
$(A',B)$. Lemma~\ref{lem:stiefel}, with $B$ as spectator variables, gives
\[
 C_b\RGamma(U_0\times\Hom(W_0,Q_0),K_{\mathrm{rel}})
 \simeq\det(A_0)^b K_{\mathrm{rel}}\qquad(b\ge0).
\]
All the subsequent character and invariant functors are for general linear
groups in characteristic zero and are exact. They commute with taking
$H^0$ of these complexes. Taking degree-zero cohomology of the derived comparison gives the two
displayed quotient rings.

We check the characters and the map. The actions are
\[
 A_0\mapsto g_1A_0h^{-1},\qquad
 A'_i\mapsto g_2A'_ih^{-1},\qquad
 B_j\mapsto hB_jg_0^{-1},
 \quad h\in\GL(Q_0).
\]
After extracting the $G_1$-covariance, a term is
$\det(A_0)^b f(A',B)$. The first factor has internal covariance
$\det(h)^{-b}$. To take $\GL(Q_0)$-invariants, the second factor must
therefore have covariance $\det(h)^b$. The remaining external characters
are $\det(g_0)^{-a}$ and $\det(g_2)^c$. We obtain
\[
 (R_\Gamma)_{(-a,b,c)}\simeq
 \left(
 \mathbb C[A',B]/(A'_iB_j-A'_jB_i)
 \right)_{(-a,b,c)}.
\]
On the open where $A_0$ is invertible, change the internal frame to set
$A_0=I$. Then $X_j=B_j$ and $Z_{ij}=A'_iB_j$. Thus this is the actual
map~\eqref{eq:actual-substitution}. More formally, the natural
multiplication description in Lemma~\ref{lem:stiefel} identifies its inverse
on the entire complex, and evaluation at $A_0=I$ gives this substitution.
Since the coefficient module is polynomial in the independent square
block $A_0$, multiplication by its determinant is injective on that module. The second assertion of
Proposition~\ref{prop:algebra-duality} is proved.

\subsection{Nonvanishing in the effective chamber}

\begin{proposition}
\label{prop:nonzero}
Assume the positive integer balance \eqref{eq:algebra-balance}, and suppose
\[
 0<k<n,\qquad a\ge(a-b)(n-1).
\]
Then $\mathcal B_\theta$ and the determinant pairing of
Proposition~\ref{prop:algebra-duality} are nonzero.
\end{proposition}

\begin{proof}
Put $\tau=a-b=ck/n$. This is a positive integer and $n\tau=kc$.
On the open where $X_0$ is invertible set
\[
 P=X_1X_0^{-1},\qquad Y=Y_0,
 \qquad
 \mathcal K(P,Y)=
 \begin{pmatrix}Y\\YP\\\vdots\\YP^{n-1}\end{pmatrix}.
\]
Let $L$ be the finite-dimensional span of products of $\tau$ maximal
$n\times n$ minors of $\mathcal K$. Under
\[
 (P,Y)\longmapsto(gPg^{-1},hYg^{-1}),
 \quad g\in\GL_n,\ h\in\GL_k,
\]
every maximal minor has $g$-covariance $\det(g)^{-1}$, and its span is
$\GL_k$-stable. Hence all of $L$ has $g$-covariance $\det(g)^{-\tau}$.

Fix a diagonal $P_0$ with distinct eigenvalues $\lambda_1,\ldots,\lambda_n$.
For each $i$ let
\[
 f_i(z)=\prod_{j\ne i}\frac{z-\lambda_j}{\lambda_i-\lambda_j}.
\]
Its degree is $n-1$ and $f_i(P_0)$ projects onto the $i$th coordinate.
For arbitrary covectors $h_i\in(\mathbb C^k)^*$, multilinearity of the
determinant gives
\[
 \det\begin{pmatrix}
 h_1Yf_1(P_0)\\ \vdots\\h_nYf_n(P_0)
 \end{pmatrix}
 =\prod_{i=1}^n h_i(Y_{\bullet i}).
\]
The determinant on the left is a linear combination of maximal Krylov
minors. Conversely each such minor has degree one in each column of $Y$
at this diagonal specialization. Products show that evaluation at $P_0$
is a surjective $\GL_k$-equivariant map from $L$ onto the space of
polynomials of multidegree $(\tau,\ldots,\tau)$ in those columns.

There is an explicit nonzero polynomial of the desired $\GL_k$-covariance
in that image. Number the columns modulo $n$, and put
\[
 J_j=(jk,jk+1,\ldots,jk+k-1)\pmod n\quad(0\le j<c),
 \qquad H(Y)=\prod_{j=0}^{c-1}\det Y_{J_j}.
\]
Here $Y_{J_j}$ is the submatrix with the indicated ordered columns.
Their order fixes the sign of each determinant.
As $k<n$, its entries are distinct. The complete list of entries is
$0,1,\ldots,ck-1$ modulo $n$. Since $ck=n\tau$, each column appears
exactly $\tau$ times. The polynomial $H$ is a product of nonzero maximal
minor polynomials, hence is nonzero, and
$H(hY)=\det(h)^cH(Y)$. Exactness of reductive character extraction lifts
$H$ to $f(P,Y)\in L$ satisfying
\[
 f(gPg^{-1},hYg^{-1})=
 \det(g)^{-\tau}\det(h)^c f(P,Y),
 \qquad f(P_0,Y)=H(Y).
\]

We must bound the denominator after replacing $P$ by $X_1X_0^{-1}$.
Let $\delta=\det X_0$, and localize the ambient polynomial ring at its
prime divisor $(\delta)$. Complete this discrete valuation ring, calling
it $R$. The matrix
\[
 T=\delta P=X_1\operatorname{adj}(X_0)
\]
is integral over $R$. Modulo $\delta$ it has rank one and nonzero trace
at the generic point. Nonvanishing of the trace can be checked, for example,
at $X_0=\operatorname{diag}(0,1,\ldots,1)$ and $X_1=I$.
Thus its characteristic polynomial modulo $\delta$ is
$z^{n-1}(z-u)$ with $u\ne0$.

Hensel factorization lifts these two coprime factors to monic coprime
factors over $R$. Bezout polynomials in $T$ give complementary idempotents,
and hence an invariant decomposition
$R^n=L_1\oplus L_0$ of ranks $1$ and $n-1$. On $L_0$, the reduction of
$T$ is zero, so $P=T/\delta$ is integral. On $L_1$ it has a pole of order
one. In an integral invertible basis adapted to this decomposition,
every row $YP^j$ is integral in the last $n-1$ columns, and its first
entry has pole order at most $j$. An $n\times n$ determinant uses the
first column exactly once. Its expansion along that column therefore
shows that every maximal minor of $\mathcal K$ has pole order at most
$n-1$. An integral invertible change of basis changes such a determinant
only by a unit. Products of $\tau$ minors have pole order at most
$\tau(n-1)$, as does their linear combination $f$.

It follows that
\[
 F(X,Y)=(\det X_0)^a f(X_1X_0^{-1},Y_0)
\]
is an ambient polynomial because $a\ge\tau(n-1)$. Its only possible
denominator was a power of the
irreducible polynomial $\delta$, and its valuation along that divisor
is now nonnegative. Under the three vertex groups, its covariance is
\[
 \det(g_0)^{-a}\det(g_1)^{a-\tau}\det(g_2)^c
 =\det(g_0)^{-a}\det(g_1)^b\det(g_2)^c.
\]
It remains nonzero in the raw quotient $\mathcal B$. To check this, take
\[
 X_0=I,\quad X_1=P_0,\quad X_2=0,
 \qquad Y_0=Y,\quad Y_1=YP_0,\quad Y_2=0.
\]
All three matrix relations hold. Choose $Y$ with $H(Y)\ne0$; then
$F=H(Y)\ne0$. We have constructed a nonzero element of
$\mathcal B_\theta$. Proposition~\ref{prop:algebra-duality} identifies its
dual with $\mathscr G$ by the universal tensor, so that tensor is nonzero
as well.
\end{proof}

\section{The symmetric Beilinson presentation}
\label{sec:plane-geometry}

\begin{theorem}[Symmetric presentation]\label{thm:plane}
Let $n,s,r,d$ be integers satisfying
\begin{equation}\label{eq:main-chamber}
 n>s\ge1,\qquad r\ge\max\{2,s\},\qquad
 \frac{rn}{s}\in\mathbb Z,\qquad
 d>\frac rs(n-s)(n+1).
\end{equation}
For $\rho=(s,0,s-n)$ and $\sigma=(r,dH,rn/s)$, the determinant lines
descend to $M_\rho$ and $M_\sigma$, and the canonical map
\eqref{eq:main-sd} is an isomorphism between nonzero spaces.
\end{theorem}

We retain the integers of Theorem~\ref{thm:plane} and put
\[
 k=n-s,\qquad q=\frac rs,\qquad c=qn,\qquad
 \tau=qk=c-r,\qquad b=d-2\tau,\qquad a=b+\tau.
\]
Thus $q\geq1$, $k\geq1$, $\tau\in\mathbf Z$, and the strict bound in the
theorem is equivalent to
\begin{equation}
 b>qk(n-1).
 \label{eq:plane-b-bound}
\end{equation}
In particular $a,b,c$ are positive integers and $an=bn+ck$.
Write $\alpha=(n,n,k)$ and $\theta=(-a,b,c)$. Throughout this section,
semistability of a representation means that every subrepresentation of
dimension $\beta$ satisfies $\theta(\beta)\geq0$. Its character line has
fiber character $\prod_i\det(g_i)^{\theta_i}$; its sections on an affine
representation scheme are functions satisfying
$f(gx)=\prod_i\det(g_i)^{\theta_i}f(x)$.

\subsection{A numerical inequality for every subdimension}

The Euler form of the Beilinson algebra in the order of vertices used here is
\begin{equation}
 \chi_Q(u,v)=\sum_{i=0}^2u_iv_i-3u_0v_1-3u_1v_2+3u_0v_2.
 \label{eq:plane-euler}
\end{equation}
The last term comes from the three commutativity relations from vertex $0$
to vertex $2$.

\begin{lemma}
\label{lem:plane-box}
Suppose \eqref{eq:plane-b-bound} holds. For every integral vector
$\beta=(x,y,z)$ with $0\leq x,y\leq n$, $0\leq z\leq k$ and
$\beta\ne0,\alpha$, one has
\begin{equation}
 \theta(\beta)<0\quad\Longrightarrow\quad
 \theta(\beta)+\chi_Q(\beta,\alpha-\beta)<0.
 \label{eq:plane-box}
\end{equation}
Moreover, the signs of $\theta(\beta)$ agree, including zero, with those of
the polynomial
\[
 (-st+k)x+(st-2k)y+nz
\]
for sufficiently large real $t$.
\end{lemma}

\begin{proof}
The character and the Euler expression are
\begin{align}
 \theta(\beta)&=b(y-x)-qkx+qnz,\label{eq:box-character}\\
 \chi_Q(\beta,\alpha-\beta)
 &=x(n-x)+y(n-y)+z(k-z)\notag\\
 &\hspace{8mm}-3x(n-y)-3y(k-z)+3x(k-z).
 \label{eq:box-euler-expanded}
\end{align}
If $y>x$, then $x\leq n-1$, and
$\theta(\beta)\geq b-qk(n-1)>0$. This case cannot occur in the premise
of \eqref{eq:plane-box}.

If $x=y$ and $\theta(\beta)<0$, put $D=kx-nz>0$. Expanding
\eqref{eq:box-euler-expanded} gives
\begin{equation}
 \chi_Q(\beta,\alpha-\beta)-D
 =-(x-z)(n+k-x-z).
 \label{eq:box-equal}
\end{equation}
Since $n>k$ and $kx>nz$, one has $x>z$. The second factor is positive:
it could vanish in the indicated box only at $x=n,z=k$, where $D=0$.
As $q\geq1$, we obtain
$\theta(\beta)+\chi_Q= -qD+\chi_Q\leq-D+\chi_Q<0$.

It remains to consider $x>y$. Put
\[
 h=x-y\geq1,\qquad \varepsilon=b-qk(n-1)>0,
 \qquad D=k(n-1)h+kx-nz.
\]
The inequalities $x\geq h$ and $z\leq k$ give
\begin{equation}
 D\geq k(n-1)h+kh-nk=kn(h-1)\geq0,
 \qquad\theta(\beta)=-\varepsilon h-qD<0.
 \label{eq:box-D}
\end{equation}
On substituting $y=x-h$, set
$F(x,h,z)=\chi_Q(\beta,\alpha-\beta)-D$. Then
\begin{align}
 F(x,h,z)
 ={}&x^2-(h+k+n)x-h^2-hkn+4hk-hn-3hz\notag\\
 &\hspace{35mm}+(k+n)z-z^2.
 \label{eq:box-F}
\end{align}
This is convex as a function of $x\in[h,n]$. Direct subtraction gives
\begin{align}
 F(n,h,z)-F(h,h,z)&=k(h-n)\leq0,\label{eq:box-endpoints}\\
 F(h,h,z)-F(1,1,z)
 &=-(h-1)\{h+k(n-3)+2n+3z+1\}\leq0.
 \label{eq:box-h-reduction}
\end{align}
The brace in the second line is positive. For $n\geq3$ this is immediate;
for $n=2$, necessarily $k=1$, and it is again positive. Finally, for
$t=k-z\in\mathbf Z_{\geq0}$ and $s=n-k\geq1$,
\begin{equation}
 F(1,1,z)=-2n-1+t(3-s-t)\leq-2n.
 \label{eq:box-last}
\end{equation}
Indeed $t(3-s-t)\leq t(2-t)\leq1$ for an integer $t\geq0$.
Equations \eqref{eq:box-endpoints}--\eqref{eq:box-last} show that
$F\leq-2n$. Therefore
\[
 \theta(\beta)+\chi_Q(\beta,\alpha-\beta)
 =-\varepsilon h-(q-1)D+F<0.
\]

These same three cases prove the assertion about signs. The leading
coefficient of the polynomial character is $s(y-x)$. For $x=y$ its
constant term is $nz-kx$, and \eqref{eq:box-character} is $q$ times
that constant term.
\end{proof}

\subsection{Restriction from the derived relation space}

Let $V_0,V_1,V_2$ have dimensions $n,n,k$, let
$G_\alpha=\GL(V_0)\times\GL(V_1)\times\GL(V_2)$, and let $\mathfrak X$
be the quotient by $G_\alpha$ of the derived zero locus of
\[
 Y_iX_j-Y_jX_i=0\qquad(0\leq i<j\leq2).
\]
Its classical coordinate ring is $\mathcal B$. We denote its character
line by $L_\theta$.

We first specify the derived structure. In the path algebra, add three
arrows of degree $-1$ from $0$ to $2$, with differential the three
commutativity relations. There are no arrows entering $0$ or leaving $2$;
hence a new arrow has no nontrivial composable path on either side. The
three relations are linearly independent in the nine-dimensional space of
paths of length two. The resulting relative semi-free differential graded
algebra has no negative cohomology, and its degree-zero cohomology is the
Beilinson algebra. Applying the representation functor therefore gives
exactly the finite Koszul algebra on the $3nk$ scalar relation entries.
In particular this construction retains the ordinary relation ideal in
degree zero.

Thus $\mathfrak X$ is an algebraic derived stack of finite presentation,
with affine diagonal and bounded structure sheaf. Its cotangent complex
is perfect of amplitude $[-1,1]$; equivalently it is quasi-smooth. The
deformation complex at a representation is
\begin{equation}
 \bigoplus_{i=0}^2\End(V_i)
 \longrightarrow
 \Hom(V_0,V_1)^{\oplus3}\oplus\Hom(V_1,V_2)^{\oplus3}
 \longrightarrow\Hom(V_0,V_2)^{\oplus3}.
 \label{eq:quiver-deformation}
\end{equation}
Its terms are in cohomological degrees $0,1,2$. For
$\xi=(\xi_0,\xi_1,\xi_2)$ and arrow variations $(\dot X_i,\dot Y_i)$,
the differentials are
\begin{align*}
 d_0(\xi)_i&=(\xi_1X_i-X_i\xi_0,\ \xi_2Y_i-Y_i\xi_1),\\
 d_1(\dot X,\dot Y)_{ij}
 &=\dot Y_iX_j+Y_i\dot X_j-\dot Y_jX_i-Y_j\dot X_i
       \quad(i<j).
\end{align*}
Their composite is
$\xi_2(Y_iX_j-Y_jX_i)-(Y_iX_j-Y_jX_i)\xi_0=0$.
This complex computes the $\Ext$ groups over the Beilinson algebra;
its shift by $1$ is the tangent complex.

\begin{proposition}
\label{prop:plane-derived-restriction}
Under \eqref{eq:plane-b-bound}, restriction induces an equivalence
\begin{equation}
 \RGamma(\mathfrak X,L_\theta)
 \xrightarrow{\sim}
 \RGamma(\mathfrak X^{\theta\text{-ss}},L_\theta).
 \label{eq:derived-restriction}
\end{equation}
\end{proposition}

\begin{proof}
Use the norm
\[
 \|\lambda\|^2=
 \sum_{v=0}^2\sum_{j=1}^{\alpha_v}\lambda_{v,j}^2
\]
on one-parameter subgroups. By \cite[Theorem~3.8 and Corollary~3.9]{Hoskins},
the Harder--Narasimhan and Hesselink stratifications for the bound quiver
agree, including their quotient stacks. There are finitely many types.
The classical strata have unique derived lifts
\cite[Lemma~1.2.3]{HL}. Removing strata in the order of the stratification,
we may work with a single closed derived $\Theta$-stratum
$i:\mathfrak S\hookrightarrow\mathfrak X'$ in the open that remains.
Its center will be denoted by $\mathfrak Z$.

Here is the local-cohomology criterion we use. For an algebraic derived
stack locally almost finitely presented with affine diagonal over a
locally noetherian base, \cite[Proposition~2.1.3]{HL} identifies
$\RHom(F,G)$ with its restriction off a closed $\Theta$-stratum if
$i^*F$ has baric weights at least $w$ and $G\in\mathrm{QC}(\mathfrak X')^{<w}$.
Here $\mathrm{QC}$ denotes the derived category of quasi-coherent complexes.
When the structure sheaf is bounded, the latter condition is equivalent to
$i^{\mathrm{QC},!}G\in\mathrm{QC}(\mathfrak S)^{<w}$
\cite[\S1.7.1]{HL}. These hypotheses hold for every open $\mathfrak X'$ here.

We calculate this last weight for our perfect line. Both $\mathfrak X'$
and $\mathfrak S$ are quasi-smooth
\cite[Lemma~3.1.4]{HL}, so their dualizing complexes are shifted invertible
complexes. Coherent duality for a closed immersion
\cite[Appendix B, pp.~88--89]{HL} gives
\begin{equation}
 i^{\mathrm{QC},!}\mathcal O_{\mathfrak X'}
 \simeq\omega_{\mathfrak S}\otimes i^*\omega_{\mathfrak X'}^{-1},
 \qquad
 i^{\mathrm{QC},!}L_\theta
 \simeq i^*L_\theta\otimes
 i^{\mathrm{QC},!}\mathcal O_{\mathfrak X'}.
 \label{eq:shriek-line}
\end{equation}
On a closed affine chart the quasi-coherent right
adjoint is derived Hom along the corresponding algebra map. On a bounded
coherent input it agrees with coherent shriek. Writing
$\mathcal O_{\mathfrak X'}=\omega_{\mathfrak X'}\otimes
\omega_{\mathfrak X'}^{-1}$ and using the projection formula for the
perfect inverse line gives the first identity; the second uses that
$L_\theta$ is dualizable. These identities descend from the charts.
The graded fiber weights of the dualizing complexes are the determinant
weights of their cotangent complexes
\cite[Proposition~3.1.5 and Corollary~3.1.5.1]{HL}.

Let the associated graded representation have dimensions
$d_1,\ldots,d_\ell$ and weights $w_1>\cdots>w_\ell$. The adapted
weights are proportional to $-\theta(d_i)/|d_i|$, where
$|d_i|=d_{i,0}+d_{i,1}+d_{i,2}$. Put
$\beta_t=d_1+\cdots+d_t$. The total slope is zero, and every proper HN
prefix has strictly positive slope $-\theta(\beta_t)/|\beta_t|$;
in particular $\theta(\beta_t)<0$.

Here a superscript $>0$ denotes the direct sum of positive-weight
parts on the center. We compute the normal weight including the relations. For $i<j$,
a tangent map from the $i$th graded factor to the $j$th has weight
$w_j-w_i<0$. The dual cotangent map has positive weight. The vertex,
arrow and relation terms in \eqref{eq:quiver-deformation} have signs
$-,+,-$ in the cotangent determinant. Consequently
\begin{equation}
 \eta:=\operatorname{wt}\det(\mathbb L_{\mathfrak X'}^{>0}|_{\mathfrak Z})
 =-\sum_{i<j}(w_i-w_j)\chi_Q(d_i,d_j).
 \label{eq:normal-weight}
\end{equation}
The relative dualizing line in \eqref{eq:shriek-line} has weight $-\eta$.
The character line has weight $\sum_iw_i\theta(d_i)$. Bilinearity gives
\[
 \chi_Q(\beta_t,\alpha-\beta_t)=\sum_{i\le t<j}\chi_Q(d_i,d_j).
\]
The coefficient of $\chi_Q(d_i,d_j)$ after summing over $t$ is
$\sum_{t=i}^{j-1}(w_t-w_{t+1})=w_i-w_j$. Also
\[
 \sum_iw_i\theta(d_i)
 =\sum_{t=1}^{\ell-1}(w_t-w_{t+1})\theta(\beta_t)
       +w_\ell\theta(\alpha)
 =\sum_{t=1}^{\ell-1}(w_t-w_{t+1})\theta(\beta_t).
\]
Consequently
\begin{align}
 \operatorname{wt}(i^{\mathrm{QC},!}L_\theta)
 &=\sum_iw_i\theta(d_i)
   +\sum_{i<j}(w_i-w_j)\chi_Q(d_i,d_j)\notag\\
 &=\sum_{t=1}^{\ell-1}(w_t-w_{t+1})
   \{\theta(\beta_t)+\chi_Q(\beta_t,\alpha-\beta_t)\}<0.
 \label{eq:window-prefix-identity}
\end{align}
The strict inequality follows from Lemma~\ref{lem:plane-box}. Since
$i^{\mathrm{QC},!}L_\theta$ is a shifted line, this fiber calculation is
the required strict baric bound by \cite[Lemma~1.5.4]{HL}.

Apply the quoted restriction theorem with $F=\mathcal O_{\mathfrak X'}$,
$G=L_\theta$ and $w=0$. The pullback of $F$ has weight zero, whereas
\eqref{eq:window-prefix-identity} gives the required negative shriek
weight for $G$. It follows that derived global sections are unchanged on
removing $\mathfrak S$. Induction over the finite stratification proves
\eqref{eq:derived-restriction}.
\end{proof}

\subsection{The semistable locus and its determinant line}

\begin{proposition}
\label{prop:rho-sections}
Restriction of polynomial covariants gives an isomorphism
\begin{equation}
 \mathcal B_\theta\xrightarrow{\sim}H^0(M_\rho,\Theta_\sigma).
 \label{eq:rho-sections}
\end{equation}
\end{proposition}

\begin{proof}
We use the second Beilinson equivalence of \cite[\S5.2]{Maiorana}, namely
\[
 \Psi(F)=\RHom(\mathcal O\oplus\mathcal O(1)\oplus\mathcal O(2),F)[1],
\]
with vertices in the order $(\mathcal O(2),\mathcal O(1),\mathcal O)$.
For a class $(R,DH,\chi)$ its dimension vector and polynomial character are
given in \cite[equations~(5.2)--(5.3)]{Maiorana}. For
$\rho=(s,0,-k)$ they are
\begin{equation}
 \alpha=(n,n,k),\qquad
 \theta_G(t)=(-st+k,st-2k,n).
 \label{eq:maiorana-character}
\end{equation}
The admissible region of \cite[Theorem~5.4]{Maiorana} is
$-tR<tD+\chi<R$, $D\ne-R$, with the inequalities interpreted
polynomially. It contains $\rho$. That theorem is obtained from
\cite[Corollary~4.15]{Maiorana}, which identifies the moduli stacks of
semistable objects before identifying their coarse moduli spaces.

Our finite character is $q\theta_G(d/r)$, and
Lemma~\ref{lem:plane-box} shows that it has exactly the same signs on
all subdimension vectors as the polynomial character. Thus its entire
semistable stack is the stack of Gieseker-semistable sheaves of class
$\rho$.

For any such sheaf $F$, slope semistability and $K_{\mathbf P^2}=-3H$
give
\[
 \Ext^2(F,F)=\Hom(F,F(-3))^\vee=0.
\]
The complex \eqref{eq:quiver-deformation}, under the derived equivalence,
computes these same Ext groups. Its last cohomology is therefore zero at
every semistable point. The derivative of the relation map is surjective
there. The semistable derived locus is consequently the ordinary smooth
semistable stack.

Every semistable $F$ has
\begin{equation}
 H^0(F(-2))=H^0(F(-1))=H^0(F)=0,
 \qquad H^2(F(-2))=H^2(F(-1))=H^2(F)=0.
 \label{eq:rho-cohomology}
\end{equation}
For the first two $H^0$ groups this follows from slope semistability.
At twist zero a nonzero map $\mathcal O\to F$ would contradict Gieseker
semistability, because $\chi(F)/s=-k/s<0<\chi(\mathcal O)$.
For $H^2$, Serre duality reduces to the vanishing of maps from $F$
to $\mathcal O(-1),\mathcal O(-2),\mathcal O(-3)$, respectively.
Riemann--Roch gives
\[
 \dim H^1(F(-2))=n,\qquad \dim H^1(F(-1))=n,
 \qquad\dim H^1(F)=k.
\]
Multiplication by the three linear forms gives the arrows $X_i,Y_i$;
their compositions satisfy the commutativity relations.
The character line $L_\theta$ is the determinant line $\Theta_\sigma$:
the Gaeta class of $\sigma$ is
$[\mathcal O(-1)^b\oplus\mathcal O^c]-[\mathcal O(-2)^a]$, and
\eqref{eq:rho-cohomology} gives the determinant exponents $(-a,b,c)$.

For descent, write a closed
polystable point as $F=\bigoplus_jF_j\otimes\mathbf C^{m_j}$. Each
stable factor has rank $s_j>0$, first Chern class zero, and
$\chi(F_j)/s_j=-k/s$. Its dimension vector is $(s_j/s)\alpha$.
The factor $\GL_{m_j}$ of the stabilizer acts on $L_\theta$ by
$\det^{\theta((s_j/s)\alpha)}=1$. The line therefore descends by
\cite[Theorem~10.3]{Alper}. Exact pushforward and the structure-sheaf
identity for the good moduli morphism identify its sections on the stack
with those on $M_\rho$.

On the affine derived quotient, reductivity of $G_\alpha$ makes extraction
of a character summand exact. Hence
$H^0\RGamma(\mathfrak X,L_\theta)=\mathcal B_\theta$.
Now \eqref{eq:rho-sections} follows from
Proposition~\ref{prop:plane-derived-restriction} and the classical
description of its semistable endpoint.
\end{proof}

The space $M_\rho$ is nonempty by a direct construction. Choose $n$
distinct points $p_i$ and covectors $\ell_i\in(\mathbf C^s)^\vee$ such
that any $s$ are independent, and take the kernel
\[
 0\longrightarrow F\longrightarrow\mathcal O^s
 \longrightarrow\bigoplus_{i=1}^n\mathcal O_{p_i}\longrightarrow0.
\]
It has class $\rho$ and is slope-semistable. A saturated subsheaf of
$\mathcal O^s$ of rank $h$ and first Chern class zero is
$W\otimes\mathcal O$ for a constant $h$-plane $W$. Indeed its Pl\"ucker
coordinates, after taking the reflexive hull, are constant sections of
its trivial determinant; saturation then gives the asserted subsheaf.
At most $s-h$ of the covectors vanish on $W$. Thus any rank-$h$ subsheaf
of $F$ of slope zero, for $0<h<s$, has Euler characteristic at most
$h-(n-s+h)=-k$. Its reduced constant term is at most $-k/h<-k/s$.
Subsheaves of negative slope cannot destabilize. This proves Gieseker
stability; for $s=1$ the construction is the usual ideal sheaf.

\subsection{A boundary estimate for complete prioritary families}

For a torsion-free sheaf of rank $R$ on the plane, write
\[
 \mu(E)=\frac{c_1(E)H}{R},\qquad
 \Delta(E)=\frac{\mu(E)^2}{2}-\frac{\ch_2(E)}R.
\]
Call $E$ line-prioritary if $\Ext^2(E,E(-1))=0$.

\begin{lemma}
\label{lem:plane-prioritary-boundary}
Let $S$ be a smooth finite type parameter scheme carrying a flat family
of torsion-free line-prioritary sheaves on $\mathbf P^2$, of fixed rank
$R\geq2$ and discriminant $\Delta$. Suppose its classifying morphism to
the stack of line-prioritary sheaves is smooth. If
\begin{equation}
 \Delta\geq1+\frac1R,
 \label{eq:prioritary-bound}
\end{equation}
then the complement of its slope-stable locus has codimension at least
two. In particular a nonempty such family has a nonempty stable open.
\end{lemma}

\begin{proof}
Suppose an irreducible component $Z$ of the nonstable locus had
codimension at most one. At its geometric generic point take the
saturated slope-Harder--Narasimhan filtration and refine its semistable
factors into slope-stable factors. Denote the resulting factors by $G_i$,
their ranks by $R_i>0$, their slopes by
$\mu_1\geq\cdots\geq\mu_\ell$, and their discriminants by
$\Delta_i\geq0$. There are at least two factors, including when the
original sheaf is strictly slope-semistable. A same-slope refinement can
be obtained by choosing a same-slope subobject of minimum positive rank,
saturating it, and proceeding with the torsion-free quotient. Bogomolov's
inequality gives $\Delta_i\geq0$ for all these factors.

The flag descends to a finite extension of the generic field and spreads
over a dense open of the corresponding cover. Choose a fixed line
avoiding the finite singularity sets of all factors and prefixes at the
generic point. On a neighborhood of that point the restrictions are
bundles and the prefixes restrict as subbundles.
The restriction morphism to the stack of bundles on the line is smooth
by \cite[Lemma~4]{Walter} and the classifying hypothesis.

A bundle $V=\bigoplus_{j=1}^R\mathcal O(e_j)$ on $\mathbf P^1$, with
$e_1\geq\cdots\geq e_R$, has splitting stratum of codimension
\begin{equation}
 h^1(\End V)=\sum_{i<j}\max(e_i-e_j-1,0).
 \label{eq:splitting-codimension}
\end{equation}
Indeed the bundle stack has dimension $-R^2$, the splitting stratum has
dimension $-h^0(\End V)$, and their difference is the displayed number.
Codimension at most one allows only a balanced type or
\begin{equation}
 \mathcal O(t+1)\oplus\mathcal O(t)^{R-2}\oplus\mathcal O(t-1).
 \label{eq:one-jump}
\end{equation}
The complement of these types is closed of codimension at least two
\cite[Lemma~3]{Walter}, so its smooth inverse image cannot contain the
generic point of $Z$.

For a rank-$A$ subbundle of a balanced type, the largest possible degree
excess over $A\deg(V)/R$ is
$\min(A,e)-Ae/R\leq A(R-A)/R$, where $e$ is the number of upper
summands. For \eqref{eq:one-jump}, the excess is at most one. Since
$A(R-A)\geq R-1$, every prefix of rank
$A_j=R_1+\cdots+R_j$ therefore satisfies
\begin{equation}
 S_j:=\sum_{i\leq j}R_i(\mu_i-\mu(E))
 \leq\frac{A_j(R-A_j)+1}{R}.
 \label{eq:prefix-excess}
\end{equation}

Set $w_{ij}=R_iR_j$, $d_{ij}=\mu_i-\mu_j\geq0$, and
\[
 U=\sum_{i<j}w_{ij}d_{ij},\quad
 V_2=\sum_{i<j}w_{ij}d_{ij}^2,\quad
 W=\sum_{i<j}w_{ij},\quad L=\mu_1-\mu_\ell.
\]
Write $\delta_j=\mu_j-\mu_{j+1}$ and $\mu=\mu(E)$. Reordering the
finite sums gives
\begin{align*}
 U&=\sum_{i<j}R_iR_j\sum_{t=i}^{j-1}\delta_t
   =\sum_t\delta_t\Bigl(\sum_{i\le t}R_i\Bigr)
                       \Bigl(\sum_{j>t}R_j\Bigr)
   =\sum_t A_t(R-A_t)\delta_t,\\
 V_2&=\frac12\sum_{i,j}R_iR_j(\mu_i-\mu_j)^2
   =R\sum_iR_i\mu_i^2-\Bigl(\sum_iR_i\mu_i\Bigr)^2
   =R\sum_iR_i(\mu_i-\mu)^2.
\end{align*}
Since $\sum_iR_i(\mu_i-\mu)=0$, we also have
\begin{align*}
 \sum_{j=1}^{\ell-1}\delta_jS_j
 &=\sum_{i=1}^{\ell}R_i(\mu_i-\mu)
                         \sum_{j=i}^{\ell-1}\delta_j\\
 &=\sum_iR_i(\mu_i-\mu)(\mu_i-\mu_\ell)
   =\sum_iR_i(\mu_i-\mu)^2.
\end{align*}
The empty inner sum for $i=\ell$ is zero. Combining these identities
with \eqref{eq:prefix-excess} and
$A_j(R-A_j)\ge R-1$ yields
\begin{align}
 V_2&=R\sum_{j=1}^{\ell-1}(\mu_j-\mu_{j+1})S_j
       \leq U+L,\label{eq:abel-variance}\\
 U&=\sum_{j=1}^{\ell-1}A_j(R-A_j)(\mu_j-\mu_{j+1})
       \geq(R-1)L.
 \label{eq:abel-linear}
\end{align}
All coefficients in \eqref{eq:abel-variance} are nonnegative, which is
why the one-sided prefix estimate suffices.

Put
\[
 m_0=\min\{R-\max_iR_i,R/2\}\geq1,
 \qquad\gamma=1-m_0/R.
\]
Additivity of the Chern character gives
\[
 \ch_2(E)=\sum_iR_i\left(\frac{\mu_i^2}{2}-\Delta_i\right),
 \qquad
 \Delta(E)=\frac{\sum_iR_i\Delta_i}{R}-\frac{V_2}{2R^2}.
\]
Together with Riemann--Roch on the plane, this yields
\begin{align}
 \chi(G_i,G_j)
 &=w_{ij}\left(1+\frac{d_{ij}^2}{2}
                    -\frac{3d_{ij}}2-\Delta_i-\Delta_j\right),
 \label{eq:flag-rr}\\
 \sum_iR_i\Delta_i&=R\Delta(E)+\frac{V_2}{2R}.
 \label{eq:flag-discriminant}
\end{align}
Since $R-R_i\geq m_0$ and $\Delta_i\geq0$, these formulas imply
\begin{align}
 Q:=-\sum_{i<j}\chi(G_i,G_j)
 &\geq m_0R\Delta(E)
 -\sum_{i<j}w_{ij}
   \left(1+\frac\gamma2d_{ij}^2-\frac32d_{ij}\right).
 \label{eq:Q-start}
\end{align}
The subtracted sum is at most
\begin{align}
 W+\frac{\gamma-3}{2}U+\frac\gamma2L
 &\leq W+\frac{(\gamma-3)(R-1)+\gamma}{2}L\notag\\
 &=W+\frac{3-2R-m_0}{2}L\leq W.
 \label{eq:Q-loss}
\end{align}
Here we used both \eqref{eq:abel-variance} and
\eqref{eq:abel-linear}, with the negative sign of $\gamma-3$.

We also need the integer-rank estimate
\begin{equation}
 W\leq m_0(R-1).
 \label{eq:rank-partition}
\end{equation}
If $m=R-\max R_i\leq R/2$, the remaining positive integer ranks have
square sum at least $m$, so
\[
 W=\frac{R^2-\sum_iR_i^2}{2}
 \leq\frac{R^2-(R-m)^2-m}{2}
 =m\left(R-\frac{m+1}{2}\right)\leq m(R-1).
\]
Otherwise $m_0=R/2$, and $\sum_iR_i^2\geq R$ gives
$W\leq R(R-1)/2$. Combining
\eqref{eq:Q-start}--\eqref{eq:rank-partition}, we obtain
\begin{equation}
 Q\geq m_0\{R\Delta(E)-(R-1)\}\geq2.
 \label{eq:Q-final}
\end{equation}

We relate this number to the boundary. For $i\geq j$,
\[
 \Ext^2(G_i,G_j)=\Hom(G_j,G_i(-3))^\vee=0
\]
by the order of slopes. The factor stacks are therefore smooth of
dimension $-\chi(G_i,G_i)$, and the stack of extensions
$0\to E_{j-1}\to E_j\to G_j\to0$ has relative dimension
$-\chi(G_j,E_{j-1})$. This is the difference
$\dim\operatorname{Ext}^1(G_j,E_{j-1})-\dim\operatorname{Hom}(G_j,E_{j-1})$; the Hom automorphisms are
part of the calculation. Consequently the stack of the fixed numerical
flags has dimension
\begin{equation}
 -\sum_i\chi(G_i,G_i)-\sum_{i>j}\chi(G_i,G_j).
 \label{eq:flag-stack-dimension}
\end{equation}
These dimension statements remain valid when Hom dimensions jump:
locally the extension stack is the quotient of the two terms of a
perfect complex of amplitude $[0,1]$.

Forgetting the flag is representable by a relative Quot flag scheme,
so its image has no larger dimension. The prioritary stack itself is
smooth of dimension $-\chi(E,E)$. To see the vanishing needed here,
multiplication by an equation of the line injects
$\Hom(E,E(-3))$ into $\Hom(E,E(-2))=0$.
Subtracting \eqref{eq:flag-stack-dimension} from the ambient dimension
gives precisely $Q$. Smooth pullback to $S$ adds the same relative
dimension to both sides. Since the chosen flag exists at the geometric
generic point of $Z$ and spreads after a finite extension, its image
closure contains $Z$. Thus $\operatorname{codim}_S Z\geq Q\geq2$,
contrary to its choice. This also excludes a codimension-zero nonstable
component and proves the final assertion.
\end{proof}

\subsection{Gaeta presentations and Hartogs extension}

\begin{proposition}
\label{prop:gaeta-hartogs}
The stable torsion-free cokernels in
\[
 \mathcal P=\Hom(\mathcal O(-2)^a,
                     \mathcal O(-1)^b\oplus\mathcal O^c)
\]
form a nonempty open with complement of codimension at least two.
Their image is dense in $M_\sigma$. Pullback and extension give an
injection
\begin{equation}
 j:H^0(M_\sigma,\Theta_\rho)\hookrightarrow\mathscr G,
 \label{eq:gaeta-injection}
\end{equation}
where $\mathscr G$ is the full presentation semi-invariant space of
Proposition~\ref{prop:algebra-duality}.
\end{proposition}

\begin{proof}
Write $K=\mathcal O(-2)^a$ and $T=\mathcal O(-1)^b\oplus\mathcal O^c$.
At any fixed $p\in\mathbf P^2$, evaluation from $\mathcal P$ to
$\Hom(K_p,T_p)$ is surjective, since $\mathcal O(1)$ and
$\mathcal O(2)$ are globally generated. The rank-defect condition in
this matrix space has codimension $r+1$. Its incidence with
$\mathbf P^2$ therefore has dimension $\dim\mathcal P-r+1$.
Properness of the projection and upper semicontinuity of fiber dimension
show that the parameters with a positive-dimensional defect locus form
a closed set of dimension at most $\dim\mathcal P-r$.

Outside this set the map $K\to T$ is a sheaf injection, its cokernel
$E$ is locally free in codimension one, and its local projective
dimension is at most one. At a closed point the depth lemma gives
$\operatorname{depth}E\geq1$, excluding zero-dimensional torsion.
Local freeness in codimension one excludes one-dimensional torsion.
Thus $E$ is torsion-free. Fiberwise injectivity gives a flat cokernel
family. The torsion-free open $\mathcal P_{\mathrm{tf}}$ consequently
has complement of codimension at least $r\geq2$.

The resolution gives, for every member,
\[
 H^1(E)=H^1(E(1))=0,
 \qquad H^0(E(-1))=H^0(E(-2))=0.
\]
The first pair implies $\Ext^1(T,E)=0$. Given a deformation of $E$
over an Artin small extension, its quotient from $T$ lifts and remains
surjective. Its kernel is a flat deformation of $K$, locally free because
its special fiber is locally free. Since $\Ext^1(K,K)=0$, a chosen
trivialization of this kernel lifts. This proves that the classifying
morphism of the family is smooth. The second pair, by precomposition
with $T\twoheadrightarrow E$, gives $\Hom(E,E(-2))=0$, hence
$\Ext^2(E,E(-1))=0$. The family is line-prioritary.

Its class is $\sigma$: the rank is $b+c-a=r$, the first Chern class is
$(2a-b)H=dH$, and the Euler characteristic is $c$.
Put $\mu=d/r$ and $u=k/s>0$. Riemann--Roch yields
\begin{equation}
 \Delta(\sigma)=\frac{\mu^2+3\mu}{2}-u.
 \label{eq:gaeta-discriminant}
\end{equation}
The hypothesis gives $\mu>k+(k+1)u$. The right side of
\eqref{eq:gaeta-discriminant} is increasing for $\mu>0$, and its value
at the lower endpoint is
\begin{equation}
 \frac{k(k+3)}2+\frac{2k^2+5k+1}{2}u
       +\frac{(k+1)^2}{2}u^2>2.
 \label{eq:gaeta-discriminant-expanded}
\end{equation}
In particular $\Delta(\sigma)>1+1/r$.
Lemma~\ref{lem:plane-prioritary-boundary} now shows that the
slope-stable locus is nonempty and has complement of codimension at
least two in $\mathcal P_{\mathrm{tf}}$, and hence in $\mathcal P$.
Slope stability implies Gieseker stability, so the same assertion holds
for the stable torsion-free presentation open $\mathcal P^s$.

Its smooth classifying image is open in the stable stack.
The full plane moduli space $M_\sigma$ is irreducible by
\cite[Theorem~D]{DrezetLePotier}; the stable image is therefore dense.
The semistable stack is smooth because
$\Ext^2(E,E)=\Hom(E,E(-3))^\vee=0$, and its characteristic-zero good
quotient is reduced (in fact normal). A section vanishing after pullback
to $\mathcal P^s$ thus vanishes on $M_\sigma$.

The determinant trivialization along a presentation has character
\[
 \det_a^{-n}\det_b^n\det_c^k.
\]
The entire change-of-presentation group acts, including
$\Hom(\mathbf C^b,\mathbf C^c)\otimes H^0(\mathcal O(1))$ and its
shears on the quadratic block. The pullback of a moduli section is a
regular covariant on $\mathcal P^s$. Hartogs extension on the affine
space $\mathcal P$ extends it uniquely to a polynomial, and uniqueness
preserves covariance under the entire group. This gives
\eqref{eq:gaeta-injection}.
\end{proof}

\subsection{The canonical determinant tensor}

We verify the construction on the complete product of the two moduli
spaces. If $E,F$ are torsion-free on a smooth surface, then
$\operatorname{Tor}_i(E,F)=0$ for all $i>0$. Indeed $E$ has a locally
free resolution of length one; its first Tor with $F$ is a generically
zero subsheaf of a direct sum of copies of the torsion-free sheaf $F$.
It is therefore zero. For our two semistable classes, $F^\vee$ is a
slope-semistable bundle of slope zero, so
\begin{equation}
 H^2(E\otimes F)=\Hom(E,F^\vee(-3))^\vee=0
 \label{eq:product-H2}
\end{equation}
because $\mu(E)=d/r>0$. On the plane the tensor Euler characteristic is
\[
 \chi(E\otimes F)
 =r\chi(F)+s\chi(E)-rs+c_1(E)c_1(F)
 =-rk+sc-rs=0.
\]
Relative perfectness, the fiberwise Tor vanishing and
\eqref{eq:product-H2} imply that the derived pushforward in a family
has amplitude $[0,1]$ and Euler rank zero. Its inverse determinant
therefore has its canonical determinant section, with the convention
of \cite{LePotier}.

For a stable Jordan--H\"older factor $G$ of a $\sigma$-sheaf,
$\chi(G)/\rk(G)=n/s$, so
\begin{equation}
 \chi(G\otimes\rho)=s\chi(G)-n\rk(G)=0.
 \label{eq:sigma-descent}
\end{equation}
For a stable factor $F_j$ of a $\rho$-sheaf, $c_1(F_j)=0$ and
$\chi(F_j)/\rk(F_j)=-k/s$, so
\begin{equation}
 \chi(\sigma\otimes F_j)
 =r\chi(F_j)+(c-r)\rk(F_j)=0.
 \label{eq:rho-descent}
\end{equation}
The multiplicity groups at all closed polystable points consequently
act trivially on the determinant lines. By \cite[Theorem~10.3]{Alper}
the two lines, and their product section, descend to the complete good
moduli spaces.

The determinant line on the product is
$\Theta_\sigma\boxtimes\Theta_\rho$, up to a fixed one-dimensional
factor. We give the K-theoretic verification to make the separation of
the two factors explicit. The resolution of the diagonal is
\[
 0\longrightarrow\mathcal O(-2)\boxtimes\Omega^2(2)
 \longrightarrow\mathcal O(-1)\boxtimes\Omega^1(1)
 \longrightarrow\mathcal O\boxtimes\mathcal O
 \longrightarrow\mathcal O_\Delta\longrightarrow0.
\]
For a family $E$ on $\mathbf P^2\times S$, put
$e_i=[\mathcal O(-i)]$ and
$V_i=Rp_{S*}(E\otimes\Omega^i(i))[i]$, for $0\leq i\leq2$.
These are perfect coefficient complexes, and the diagonal resolution
gives
\[
 [E]=\sum_{i=0}^2e_i\boxtimes[V_i].
\]
For a family $F$ on $\mathbf P^2\times T$, define $W_j$ in the same
way. Their virtual ranks $v_i,w_j$ are constant and depend only on
$\sigma,\rho$. On $S\times T$ one therefore has
\[
 [Rp_*(E\otimes^{\mathbf L}F)]
 =\sum_{i,j=0}^2 C_{ij}[V_i]\boxtimes[W_j],
 \qquad
 (C_{ij})=(\chi(e_ie_j))=
 \begin{pmatrix}1&0&0\\0&0&1\\0&1&3\end{pmatrix}.
\]
For perfect complexes $A,B$,
$\det(A\otimes B)=(\det A)^{\rk B}\otimes(\det B)^{\rk A}$.
Thus the inverse determinant above is
\begin{equation}
 \left(\bigotimes_i(\det V_i)^{-\sum_jC_{ij}w_j}\right)
 \boxtimes
 \left(\bigotimes_j(\det W_j)^{-\sum_iC_{ij}v_i}\right).
 \label{eq:external-determinant}
\end{equation}
Fixing either family at a point identifies the corresponding variable
factor with its defining determinant line: on $S$ it is $\Theta_\rho$,
and on $T$ it is $\Theta_\sigma$. This construction is functorial on the
sheaf stacks and their atlases, so it applies without universal families
on the coarse spaces and descends by
\eqref{eq:sigma-descent}--\eqref{eq:rho-descent}. Reordering the two
factors gives the asserted external product on $M_\rho\times M_\sigma$.
A normalization of the fixed one-dimensional factor changes the
strange-duality map by one nonzero scalar.

\begin{proof}[Proof of Theorem~\ref{thm:plane}]
For $F$ of class $\rho$, tensor its Gaeta partner's resolution with $F$
and use \eqref{eq:rho-cohomology}. The derived pushforward is represented
in degrees $0,1$ by
\begin{equation}
 \mathbf C^a\otimes H^1(F(-2))
 \longrightarrow
 (\mathbf C^b\otimes H^1(F(-1)))\oplus
 (\mathbf C^c\otimes H^1(F)).
 \label{eq:actual-theta-complex}
\end{equation}
Both terms have dimension $an=bn+ck$. The differential is the
universal block evaluation matrix of
Proposition~\ref{prop:algebra-duality}: its linear entries evaluate
on $X_i$, and its quadratic entries evaluate on $Y_iX_j$.
Its determinant is exactly the pulled-back cohomological theta section.
This identification holds in families; changes of bases and unipotent
presentation shears give the same determinant transition functions on
both sides.

Let
\[
 u:(R_\Gamma)_\theta\xrightarrow{\sim}\mathcal B_\theta
       \xrightarrow{\sim}H^0(M_\rho,\Theta_\sigma)
\]
be the actual substitution from Proposition~\ref{prop:algebra-duality}
followed by Proposition~\ref{prop:rho-sections}, and let
$\lambda:(R_\Gamma)_\theta^\vee\xrightarrow{\sim}\mathscr G$ be the
pairing supplied by that universal determinant. With $j$ as in
\eqref{eq:gaeta-injection}, the identification
\eqref{eq:actual-theta-complex} proves the identity of linear maps
\begin{equation}
 j\circ\operatorname{SD}_{\rho,\sigma}
       =\lambda\circ u^\vee.
 \label{eq:actual-SD-identity}
\end{equation}
The right side is an isomorphism and $j$ is injective.
It follows first that $j$ is surjective and then that
$\operatorname{SD}_{\rho,\sigma}$ is an isomorphism.
Nonvanishing follows from Proposition~\ref{prop:nonzero} and
\eqref{eq:rho-sections}. 
\end{proof}

\section{The first exceptional mutation}
\label{sec:mutation}

We now prove Theorem~\ref{thm:mutation}. Throughout this section put
\begin{gather*}
 k=n-s,\qquad q=r/s,\qquad \tau=qk,\qquad c=qn,\\
 a=d-\tau,\qquad b=d-2\tau,\qquad e=3a-b=2d-\tau.
\end{gather*}
Thus $q\ge1$, $\tau,c$ are positive integers and
\begin{equation}
 d>qkn,\qquad a,b,e>0,\qquad en=2an+ck.
 \label{eq:mutation-parameters}
\end{equation}
The assertion about $b$ follows from $n\ge2$: $d>\tau n$ implies
$b=d-2\tau\ge1$. The relation algebra in this section has six relation labels.

\subsection{Changing the presentation in families}

Fix a three-dimensional vector space $W$ and an Euler sequence
\begin{equation}
 0\longrightarrow\mathcal O(-2)
 \xrightarrow{i}\mathcal O(-1)\otimes W
 \xrightarrow{p}\Omega^1(1)\longrightarrow0.
 \label{eq:mutation-euler}
\end{equation}
Here a fixed volume form identifies $T_{\mathbf P^2}(-2)$ with
$\Omega^1(1)$. It fixes the subsequent identifications of arrow-label
spaces and changes determinants only by a fixed nonzero scalar.

Let $A,B,C,D$ be coefficient spaces of dimensions $a,b,c,e$. The two
presentation spaces are
\begin{align*}
 \mathcal P_{\rm old}
 &=\Hom(\mathcal O(-2)\otimes A,
             \mathcal O(-1)\otimes B\oplus\mathcal O\otimes C),\\
 \mathcal P_{\rm new}
 &=\Hom(\mathcal O(-1)\otimes D,
             \Omega^1(1)\otimes A\oplus\mathcal O\otimes C).
\end{align*}
Write $\mathscr G_{\rm old}$ for the covariance space
\eqref{eq:gaeta-covariance}, and $\mathscr G_{\rm new}$ for the full
presentation-group covariance space of character
$\det_D^{-n}\det_A^{2n}\det_C^k$. Both presentation groups include the target shears.

\begin{lemma}\label{lem:mutation-castling}
There is a natural isomorphism
$\mathscr G_{\rm old}\simeq\mathscr G_{\rm new}$.
On the respective full-rank coefficient opens it is induced by an
equivalence of presentation quotient stacks in families. This equivalence
preserves the actual cohomological theta tensor, up to the fixed scalar
in~\eqref{eq:mutation-euler}.
\end{lemma}

\begin{proof}
Write $i_A=i\otimes1_A$ and $p_A=p\otimes1_A$, with the coefficient
factors ordered as $A\otimes W$. For an old map $(M,Q)$, the linear coefficient map is
$m:A\otimes W\to B$, with $M=m i_A$. On the open where $m$ is
surjective its kernel is a vector bundle $D$. Locally on any base, the
quadratic component $Q$ lifts to
$L:\mathcal O(-1)\otimes A\otimes W\to\mathcal O\otimes C$.
Indeed, applying $\Hom(-,\mathcal O)$ to
\eqref{eq:mutation-euler} gives an exact sequence
\[
 0\to\Hom(\Omega^1(1),\mathcal O)
 \to\Hom(\mathcal O(-1)\otimes W,\mathcal O)
 \to\Hom(\mathcal O(-2),\mathcal O)\to0,
\]
since $\Ext^1(\Omega^1(1),\mathcal O)=H^1(T(-1))=0$.
The new map is $(p_A|_D,-L|_D)$. Conversely, the component of a new
map into $\Omega^1(1)\otimes A$ is a coefficient map
$u:D\to A\otimes W$. On its subbundle-inclusion open take
$B=\coker u$ and extend the negative of its $\mathcal O\otimes C$
component locally to a map $L$.
Then $Q=L i_A$ recovers the old presentation.

To account for every choice and stabilizer, use the common stack of
exact coefficient sequences
\[
 0\to D\xrightarrow{u}A\otimes W\xrightarrow{m}B\to0
\]
together with $L$. Besides $\GL(A)\times\GL(B)\times\GL(C)\times\GL(D)$,
it has two commuting translation groups, acting by
\[
 L\longmapsto L+h p_A,\qquad L\longmapsto L+v m,
\]
where $h:\Omega^1(1)\otimes A\to\mathcal O\otimes C$ and
$v:\mathcal O(-1)\otimes B\to\mathcal O\otimes C$.
Quotienting by the first translation replaces $L$ by $Q$; quotienting
also by $\GL(D)$ forgets the frame of $\ker m$. The remaining action
is exactly the full old presentation group. In the reverse order the
second translation replaces $L$ by $L|_D$, and quotienting by $\GL(B)$
forgets the frame of $\coker u$, giving the full new presentation group.
The maps forgetting a lift $L$ are torsors under the indicated vector
bundles; forgetting coefficient frames gives the indicated general linear
torsors. Exact sequences of coefficient bundles split locally even over
nonreduced bases, so these constructions descend for arbitrary families.
The common quotient retains the stabilizers of the combined translation action.

The two discarded rank loci have determinantal codimensions
$3a-b+1=e+1$ and $3a-e+1=b+1$. Both are at least two.
Hartogs on each entire affine presentation space therefore extends its
regular covariants uniquely. Equivariance of the extension follows by
equality on the dense coefficient open. The character identity is
\[
 (\det D)^{-n}(\det A)^{2n}(\det C)^k
 =(\det A)^{-n}(\det B)^n(\det C)^k,
\]
because $\det D=(\det A)^3(\det B)^{-1}$ up to a constant line.
This proves the claimed isomorphism.

For the comparison of complexes put
$T=\mathcal O(-1)\otimes A\otimes W$,
$U=\Omega^1(1)\otimes A$,
$B'=\mathcal O(-1)\otimes B$ and $C'=\mathcal O\otimes C$.
Put $D'=\mathcal O(-1)\otimes D$ and write
\[
 \mathcal C=[\,T\xrightarrow{(p_A,m,-L)}U\oplus B'\oplus C'\,].
\]
Denote the old and new presentation complexes by $\mathcal C_{\rm old}$
and $\mathcal C_{\rm new}$. All three complexes have terms in degrees
$-1,0$. There are canonical short exact sequences
of complexes
\begin{align*}
 0&\longrightarrow\mathcal C_{\rm old}\longrightarrow\mathcal C
       \longrightarrow[U\xrightarrow{1}U]\longrightarrow0,\\
 0&\longrightarrow\mathcal C_{\rm new}\longrightarrow\mathcal C
       \longrightarrow[B'\xrightarrow{1}B']\longrightarrow0.
\end{align*}
The first inclusion is $i_A$ on sources and
$(b',c')\mapsto(0,b',-c')$ on targets. The quotient on sources is
$T/i_A(\mathcal O(-2)\otimes A)=U$, and its differential is the identity.
The second inclusion is $D'\hookrightarrow T$ on sources and
$(u',c')\mapsto(u',0,c')$ on targets. Here the source quotient is
$T/D'=B'$ via $m$, and the quotient differential is again the identity.
Thus both inclusions are quasi-isomorphisms. They commute with base
change and the group actions on the common stack.
Let $S$ be a common parameter base, $\mathcal F$ a family of the other
class on $X\times S$, and $\pi:X\times S\to S$ the projection.
Tensoring the two exact sequences with $\mathcal F$, applying derived
pushforward, and taking determinants identifies both theta sections with
the section of
$\bigl(\det R\pi_*(\mathcal C\otimes^{\mathbf L}\mathcal F)\bigr)^{-1}$. The identity complexes have their canonical
acyclicity trivializations. The sign on the old $C'$ summand is fixed,
so the comparison multiplies the theta tensor by a fixed nonzero scalar.
\end{proof}

\subsection{The rectangular determinant and the skew cut}

Let $E_0,E_1,E_2$ have dimensions $n,2n,k$. Write
$X_j:E_0\to E_1$ and $Z_{ij}:E_0\to E_2$, with
$Z_{ji}=-Z_{ij}$ and $Z_{ii}=0$, and set
\[
 \Gamma'=
 \begin{pmatrix}
 X_0&X_1&X_2\\
 0&Z_{01}&Z_{02}\\
 -Z_{01}&0&Z_{12}\\
 -Z_{02}&-Z_{12}&0
 \end{pmatrix},\qquad
 R'=\mathbb C[X_j,Z_{ij}\ (i<j)]/I_{2n+1}(\Gamma').
\]
The composition of the two three-dimensional arrow-label spaces for
$\mathcal O(-1),\Omega^1(1),\mathcal O$ is the alternating quotient.
In corresponding bases a new presentation has coefficients $M_j:D\to A$
and $N_{ij}:D\to C$ for $i<j$. Its universal evaluation matrix is
\begin{equation}
 \mathcal D'=
 \begin{pmatrix}\sum_jM_j\otimes X_j\\
                 \sum_{i<j}N_{ij}\otimes Z_{ij}\end{pmatrix}:
 D\otimes E_0\longrightarrow
 (A\otimes E_1)\oplus(C\otimes E_2).
 \label{eq:mutation-determinant}
\end{equation}
It is square by~\eqref{eq:mutation-parameters}. Put $\theta'=(-e,a,c)$.
The second raw ring is
\begin{equation}
 \begin{split}
 \mathcal B'=\mathbb C[X_0,X_1,X_2,Y_0,Y_1,Y_2]/(&Y_0X_0,Y_1X_1,Y_2X_2,\\
 &Y_0X_1+Y_1X_0,\ Y_0X_2+Y_2X_0,\ Y_1X_2+Y_2X_1),
 \end{split}
 \label{eq:mutation-six-relations}
\end{equation}
where $Y_i:E_1\to E_2$ and matrix equations mean all their entries.

\begin{proposition}\label{prop:mutation-raw}
The coefficient map of $\det\mathcal D'$ and the actual substitution
$Z_{ij}\mapsto Y_iX_j$ give isomorphisms
\[
 \mathscr G_{\rm new}\simeq(R'_{\theta'})^\vee,
 \qquad R'_{\theta'}\xrightarrow{\sim}\mathcal B'_{\theta'}.
\]
Both assertions concern the displayed raw ideals.
\end{proposition}

\begin{proof}
We give the rectangular character calculation. Before the alternating
quotient replace its labels by $V_1\otimes V_2$, with
$\dim V_1=\dim V_2=3$, and take all nine $Z_{ij}$ independent.
The full radical is
$\Hom(A,C\otimes V_1)$ acting on
$\Hom(D\otimes V_2^*,A\oplus C\otimes V_1)$.
The proof of Lemma~\ref{lem:free-determinant} applies to auxiliary
dimensions $(n,2n,k)$: path cancellation leaves respectively $n,2n,k$
copies, and the reverse cancellation leaves $e,a,c$ copies. Surjectivity
in both directions is therefore again for the coefficient maps of the
same tensor. Its characters are $(-n,2n,k)$ and $(-e,a,c)$.

In the parabolic Cauchy decomposition extraction of $\det(A^*)^{2n}$
forces the partition $( (2n)^a,\tau_0)$ with
$|\tau_0|=ck$ and $(\tau_0)_1\le2n$. Suppressing the one-dimensional
vertex factors, the character of its radical invariants is
\begin{equation}
 \begin{split}
 \bigoplus_{\substack{|\tau_0|=ck\\(\tau_0)_1\le2n}}
 &\left(\bigoplus_\omega
 g(\tau_0,(k^c),\omega)\mathbf S_\omega V_1^*\right)\\[-2pt]
 &\quad\otimes\left(\bigoplus_\nu
 g(((2n)^a,\tau_0),(n^e),\nu)\mathbf S_\nu V_2^*\right).
 \end{split}
 \label{eq:mutation-parabolic}
\end{equation}
For the generic matrix of size $(2n+3k)\times3n$ and rank at most $2n$,
the character of the \emph{dual} auxiliary covariance space is
\begin{equation}
 \begin{split}
 \bigoplus_{\substack{|\mu_0|=ck\\\ell(\mu_0)\le2n}}
 &\left(\bigoplus_\omega
 g(\mu_0,(c^k),\omega)\mathbf S_\omega V_1^*\right)\\[-2pt]
 &\quad\otimes\left(\bigoplus_\nu
 g((a^{2n})+\mu_0,(e^n),\nu)\mathbf S_\nu V_2^*\right).
 \end{split}
 \label{eq:mutation-rank-character}
\end{equation}
Indeed the rank bound restricts partitions to length at most $2n$,
and extracting $(a^{2n})$ from the upper block adds this rectangle.
Putting $\mu_0=\tau_0'$ identifies the two formulas, since
\[
 ((2n)^a,\tau_0)'=(a^{2n})+\tau_0',\quad
 (n^e)'=(e^n),\quad (k^c)'=(c^k),
\]
and simultaneous conjugation of two arguments preserves a Kronecker
coefficient. The dual in~\eqref{eq:mutation-rank-character} accounts
for the dual arrow labels.

On the dense open where $[X_0\ X_1\ X_2]$ has rank $2n$, write
$Z_{ij}=Y_iX_j$. A full shear adds
$(\sum_i u_i\otimes Y_i)(\sum_jM_j\otimes X_j)$ to the lower
evaluation block. Its determinant is unchanged. The generic
determinantal ring is integral, so this identity holds throughout it.
Exact reductive character extraction and the free determinant spanning
argument give an injective coefficient map from the dual rank-ring
space to the radical invariants. Formulas
\eqref{eq:mutation-parabolic}--\eqref{eq:mutation-rank-character}
make it an isomorphism of the actual determinant coefficients.

Now take $V_1=V_2=V$ and the quotient $V\otimes V\to\bigwedge^2V$.
Its dual is the skew-label inclusion, with ideal
$I_{\rm sym}=(Z_{ii},Z_{ij}+Z_{ji})$. Naturality of the free pairing
identifies functions pulled back from this quotient with the annihilator
of $(I_{\rm sym})_{\theta'}$. Full radical invariance is the annihilator
of the raw rank ideal. Their intersection is dual to the quotient by
the \emph{sum} of these two ideals. This proves the first assertion for the displayed generated ideals. In these bases
$N_{ij}$ changes by $u_iM_j-u_jM_i$; the skew evaluation convention
pairs each coefficient once with its dual skew label.

For the second assertion apply the incidence calculation
\eqref{eq:generic-collapse} with rank $2n$, source $E_0^{\oplus3}$
and target $E_1\oplus E_2^{\oplus3}$. Its proof by Cauchy and
nonnegative Borel--Weil--Bott is unchanged for these dimensions.
Pull back all degrees of the Koszul complex of the six skew-label equations. In a frame
$Q_0$ of dimension $2n$, factor the matrix as $AB$, with upper square
block $A_0:Q_0\to E_1$. The pulled-back equations are
$A'_iB_i=0$ and $A'_iB_j+A'_jB_i=0$, independent of $A_0$.
Lemma~\ref{lem:stiefel}, with its $n$ replaced by $2n$ and exponent
$a\ge0$, extracts exactly $\det(A_0)^a$ times this relation complex.
The internal action $h\in\GL(Q_0)$ on this factor is
$\det(h)^{-a}$, so invariants select covariance $\det(h)^a$ in the
remaining variables. The other characters are $\det(g_0)^{-e}$ and
$\det(g_2)^c$. Taking $H^0$ after these exact reductive operations
gives $\mathcal B'_{\theta'}$, retaining possible negative Koszul
cohomology until the comparison has been made. Evaluation at $A_0=I$
is exactly $X_j=B_j$, $Z_{ij}=A'_iB_j$. As in the proof of
Proposition~\ref{prop:algebra-duality}, the natural multiplication
by the independent square-block determinant proves that this is the
substitution on the entire character space.
\end{proof}

\subsection{The new inequality on the entire dimension box}

For $\alpha'=(n,2n,k)$ the Euler form is
\[
 \chi'(x,y)=\sum_{i=0}^2x_i y_i-3x_0y_1-3x_1y_2+6x_0y_2.
\]
The coefficient six is the number of relation labels in
\eqref{eq:mutation-six-relations}.

\begin{lemma}\label{lem:mutation-box}
For every proper nonzero integral $\beta=(u,v,z)$ with
$0\le u\le n$, $0\le v\le2n$, $0\le z\le k$, one has
\[
 \theta'(\beta)<0\quad\Longrightarrow\quad
 \theta'(\beta)+\chi'(\beta,\alpha'-\beta)<0.
\]
The signs of $\theta'(\beta)$, including zero, agree with the
polynomial character $st(v-2u)+k(u-v)+nz$.
\end{lemma}

\begin{proof}
Put $m=v-2u$ and $\varepsilon=d-qkn>0$. Then
$\theta'=m(d-qk)-qku+qnz$. If $m>0$, then $u\le n-1$ and
$\theta'\ge d-qk-qk(n-1)>0$. If $m=0$, set $D_0=ku-nz$.
The premise is $D_0>0$, and direct expansion gives
\begin{equation}
 \chi'(\beta,\alpha'-\beta)-D_0
 =z(k-z)-u(n-u)-(ku-nz)
 =-(u-z)(n+k-u-z)<0.
 \label{eq:mutation-equal}
\end{equation}
Here $n>k$ and $D_0>0$ give $u>z$; the second factor could vanish
in the box only at $u=n,z=k$, where $D_0=0$. Since $q\ge1$,
$\theta'+\chi'\le-D_0+\chi'<0$.

Suppose $m=-h<0$. Now $1\le h\le2n$ and
$\lceil h/2\rceil\le u\le n$. Set
\[
 D_0=k(n-1)h+ku-nz,\qquad
 F(u,h,z)=\chi'(\beta,\alpha'-\beta)-D_0.
\]
One has
\[
 D_0\ge k\{(n-1)h+\lceil h/2\rceil-n\}\ge0,
 \qquad\theta'=-\varepsilon h-qD_0<0.
\]
The second inequality is equality at $h=1$ and its bracket increases
with $h$. The complete Euler expansion is
\begin{equation}
 \begin{split}
 \chi'(\beta,\alpha'-\beta)
 &=u(n-u)+(2u-h)(2n-2u+h)+z(k-z)\\
 &\quad-3u(2n-2u+h)-3(2u-h)(k-z)+6u(k-z)\\
 &=u^2-nu-h^2+h(3k-2n+u-3z)+z(k-z).
 \end{split}
 \label{eq:mutation-euler-expanded}
\end{equation}
Subtracting $D_0$ gives
\[
 F=u^2+(h-k-n)u-h^2-hkn+4hk-2hn-3hz+(k+n)z-z^2.
\]
Thus $F$ is convex in $u$ and it suffices to treat its two endpoints.
Write $t_0=k-z$ and $s=n-k$. At the upper endpoint,
\begin{equation}
 F(n,h,z)=-h^2-hkn-hs+3ht_0-st_0-t_0^2<0.
 \label{eq:mutation-upper}
\end{equation}
For $n\ge3$ this follows from $t_0\le k$, since
$-hkn+3ht_0\le hk(3-n)\le0$. If $n=2$, then $k=s=1$;
the two values $t_0=0,1$ give $-h^2-3h$ and $-h^2-2$.

For the even lower endpoint put $E_j=F(j,2j,z)$, $j\ge1$.
For the odd endpoint put $O_j=F(j+1,2j+1,z)$, $j\ge0$.
Their polynomial expansions are
\begin{align*}
 E_j&=-j^2+j(-2kn+7k-5n-6z)+(k+n)z-z^2,\\
 O_j&=-j^2+j(-2kn+7k-5n-6z+1)\\
    &\quad-kn+3k-3n+1+(k+n-3)z-z^2.
\end{align*}
Subtracting successive values and substituting $z=k-t_0$, $n=s+k$
at the initial values gives
\begin{align}
 E_{j+1}-E_j&=-2j-1+k(7-2n)-5n-6z<0,
 \label{eq:mutation-even-increment}\\
 E_1&=-kn-4k-5s-1+t_0(6-s-t_0)<0,
 \label{eq:mutation-even-base}\\
 O_{j+1}-O_j&=-2j+k(7-2n)-5n-6z<0,
 \label{eq:mutation-odd-increment}\\
 O_0&=-3n+1+t_0(3-s-t_0)\le-3n+2<0.
 \label{eq:mutation-odd-base}
\end{align}
For the increments, $n\ge4$ makes $7-2n<0$; for $n=2,3$ use
$1\le k\le n-1$ directly. Since $s\ge1$ and $t_0$ is integral,
$t_0(6-s-t_0)\le6$ and $t_0(3-s-t_0)\le1$, proving both
base inequalities. The first has value at most
$-kn-4k-5s+5<0$.
Consequently $F<0$ throughout the box and
\[
 \theta'+\chi'=-\varepsilon h-(q-1)D_0+F<0.
\]
The same cases prove sign agreement: the leading coefficient of the
polynomial character is $sm$, and when $m=0$ its constant term is
$nz-ku$, whose $q$-multiple is $\theta'$. Equations
\eqref{eq:mutation-equal}--\eqref{eq:mutation-odd-base} display all
seven polynomial identities used here; their exact residuals are also
checked in the accompanying calculation certificate.
\end{proof}

\subsection{The complete first Beilinson heart}

\begin{proposition}\label{prop:mutation-sections}
The restriction of covariant functions is an isomorphism
\[
 \mathcal B'_{\theta'}\xrightarrow{\sim}
 H^0(M_\rho,\Theta_\sigma).
\]
It includes strictly semistable points and the descended determinant line.
\end{proposition}

\begin{proof}
For the first collection in \cite[\S5.1]{Maiorana}, twisted by
$\mathcal O(-1)$, the tilting bundles in vertex order are
\[
 T_0=\mathcal O(1),\qquad T_1=T_{\mathbf P^2}(-1),\qquad T_2=\mathcal O.
\]
The shifted tilting functor is
$F\mapsto\RHom(T_0\oplus T_1\oplus T_2,F)[1]$.
Its representation heart is
\[
 \mathcal K=\langle\mathcal O(-2)[1],\mathcal O(-1),
                              \mathcal O[-1]\rangle_{\rm ext}.
\]
The six symmetric relations are exactly
\eqref{eq:mutation-six-relations}. The inverse numerical class of
$(u,v,z)$ is $(-u+v-z,(2u-v)H,-z)$, so the polynomial weight for
$\rho$ is
\[
 \theta_G(u,v,z)=st(v-2u)+k(u-v)+nz,
 \qquad\theta'=q\theta_G(d/r).
\]
For a Gieseker-semistable $F$ of class $\rho$, its three derived Hom
coordinates are concentrated in degree one and have dimensions
\begin{equation}
 h^1(F(-1))=n,\qquad
 h^1(F\otimes\Omega^1(1))=2n,\qquad h^1(F)=k.
 \label{eq:mutation-cohomology}
\end{equation}
The $H^0$ vanishings follow from semistability against
$\mathcal O(1),T(-1),\mathcal O$; for the last bundle use
$\chi(F)/s=-k/s<1$. The $H^2$ vanishings follow by Serre duality
against their canonical twists, all of negative slope. Riemann--Roch
then gives~\eqref{eq:mutation-cohomology}.

We apply the polynomial region $R^G\cap S$ of
\cite[equations~(4.5)--(4.6)]{Maiorana}. In the present notation,
\[
 R^G=\{v:\rk(v)>0,\ \max_i p_{T_i(-3)}<p_v<\min_i p_{T_i}\},
\]
where polynomials are compared for large positive $t$. The least
$p_{T_i}$ is $p_{\mathcal O}$, strictly greater than $p_\rho$;
every $T_i(-3)$ has negative slope. Thus $\rho\in R^G$.
The point conditions defining $S$ require positive polynomial weight
for every nonzero subobject of the point complex, and vanishing sheaf
$H^{-1}$ for each quotient of leading weight zero.

For $x\in\mathbf P^2$, choose independent linear equations
$\ell_0,\ell_1$ cutting out $x$. The point complex is
\[
 K_x=[\mathcal O(-2)\xrightarrow{(\ell_0,\ell_1)}\mathcal O(-1)^2
                   \xrightarrow{(\ell_1,-\ell_0)}\mathcal O]
       \simeq\mathcal O_x[-1],
\]
with terms in degrees $-1,0,1$. Its proper nonzero subdimension vectors
and their weights are
\[
 \begin{array}{c|ccc}
 \beta&(0,0,1)&(0,1,1)&(0,2,1)\\\hline
 \theta_G(\beta)&n&st-k+n&2st-2k+n.
 \end{array}
\]
A nonzero source forces the whole middle space, and a nonzero constant
middle subspace has nonzero image under $(\ell_1,-\ell_0)$, proving that
the list is complete. All three polynomial weights are positive.
The whole complex has weight
$n-k=s>0$, as required by the condition on all nonzero subobjects.
Its only nonzero quotients of leading weight zero are the whole
complex and the quotient of dimension $(1,2,0)$. Their sheaf
$H^{-1}$ vanishes, in the latter case because $(\ell_0,\ell_1)$ is injective.
These verify both conditions defining $S$.

We now compare the two stability conditions.
Let $F$ be a sheaf in $\mathcal K$ which is not Gieseker-semistable,
and let $F_+$ contain all its HN factors whose reduced polynomial is
strictly greater than $p_F$, including torsion at the beginning if
present. Set $F_-=F/F_+$. For their positive-rank factors one has
\[
 p_{\min}(F_+)>p_F\ge p_{\max}(F_-).
\]
For every tilting summand $T_i$ the inequalities defining $R^G$ give
\[
 \Ext^2(T_i,F_+)=\Hom(F_+,T_i(-3))^*=0,
 \qquad \Hom(T_i,F_-)=0.
\]
Maps from torsion to a vector bundle vanish as well.
Since $F$ lies in the heart, $\Hom(T_i,F)=\Ext^2(T_i,F)=0$.
The inclusion of $F_+$ and the long exact sequence now give
$\Hom(T_i,F_+)=0$ and $\Ext^2(T_i,F_-)=0$, the latter also using
$\Ext^3(T_i,F_+)=0$ on a surface. Thus both terms lie in
$\mathcal K$, and $0\to F_+\to F\to F_-\to0$ is exact there.
The strict polynomial inequality makes it destabilizing. 

For the reverse implication, let
$K=[K^{-1}\xrightarrow{\delta^{-1}}K^0\xrightarrow{\delta^0}K^1]$
be an object of $\mathcal K$, represented by the corresponding complex
of sums of $\mathcal O(-2),\mathcal O(-1),\mathcal O$. Write
$\delta_x^{-1},\delta_x^0$ for its fiber differentials and $\omega_x$
for the fiber of $\omega_{\mathbf P^2}$ at $x$. Derived Hom to a point
and Serre duality give
\begin{equation}\label{eq:point-fiber-maps}
 \begin{split}
 \Hom_{\mathcal K}(K,K_x)&\simeq\coker(\delta_x^0)^\vee,\\
 \Hom_{\mathcal K}(K_x,K)&\simeq\ker(\delta_x^{-1})\otimes\omega_x^{-1}.
 \end{split}
\end{equation}
Indeed the first group is degree $-1$ cohomology of the dual fiber
complex. For the second, Serre duality identifies it with
$\Hom(K,\mathcal O_x[1]\otimes\omega_x)^\vee$; degree $1$ cohomology
of the dual fiber complex is $\ker(\delta_x^{-1})^\vee$.
These are the point-map identifications used in
\cite[Lemmas~4.6--4.9 and 4.12]{Maiorana}.

For a sheaf $F\in\mathcal K$ choose a quotient $Q$ whose
polynomial weight $\theta_G(Q)$ is maximal, first in its leading
coefficient and then in its constant term. Such a maximum exists
because there are finitely many subdimension vectors. Its kernel $A$
has minimal polynomial weight. If the last differential of $A$ is
not surjective at a point, it gives a nonzero map from $A$ to that
point object. Its image $J$ has positive polynomial weight by the
first point condition, so $\theta_G(\ker(A\to J))<\theta_G(A)$,
a contradiction. Thus $H^1(A)=0$.

For $Q$, successively take cokernels of nonzero maps from point
objects. Such a map exists if its first differential fails to be
injective on a fiber. A point object has leading weight zero and all
its subobjects have nonnegative leading weight, so each image has
nonpositive leading weight. A negative value would make the next
quotient of $F$ have greater leading weight, contradicting maximality.
Thus every such image has leading weight zero, and the second point
condition gives its vanishing sheaf $H^{-1}$. Each successive quotient
still has maximal leading weight. The process terminates in the
finite-length heart at a quotient with vanishing $H^{-1}$, since its
first map is fiberwise injective or the quotient is zero. The
cohomology sequences, read backwards, give $H^{-1}(Q)=0$.
The ordinary cohomology sequence of $0\to A\to F\to Q\to0$ then
makes $A,Q$ sheaves and this sequence an ordinary sheaf sequence.
If $F$ is unstable in the heart, its chosen quotient has positive
polynomial weight and the resulting sheaf sequence destabilizes $F$.
For a semistable heart object, apply the first test to the object
itself, and the second to itself as a quotient of maximal leading
weight zero. Both outer ordinary cohomology sheaves vanish, so it is
a sheaf. An equal-polynomial
Jordan--H\"older prefix obeys the same Hom and $\Ext^2$ vanishings,
so the comparison includes strictly semistable objects.

These are the comparisons of \cite[Theorem~4.14 and Corollary~4.15]{Maiorana}.
They also hold in families: the two outer Ext vanishings make the shifted
derived Hom coordinates locally free and compatible with base change;
the relative perfect inverse of a representation family whose fibers
are sheaves is flat by the fiberwise Tor-amplitude criterion.
The inverse relative tilting functors therefore identify the entire
polynomial-semistable representation and sheaf stacks.
Lemma~\ref{lem:mutation-box} identifies this locus with the
finite-character semistable stack.

The derived representation scheme is the finite Koszul zero locus of
the six groups of entries in~\eqref{eq:mutation-six-relations}.
Indeed, adjoining six arrows of degree $-1$ from vertex $0$ to vertex
$2$ gives the relative semi-free resolution: the six quadratic labels
are independent, and no nontrivial paths compose with these new
arrows. Thus the derived quotient is bounded and quasi-smooth, with
the same three-term deformation complex as
\eqref{eq:quiver-deformation}, except that the relation term has six
copies. Its first differential is $d_0$ above, and its last differential
has entries
\[
 \dot Y_iX_i+Y_i\dot X_i\quad(0\le i\le2),\qquad
 \dot Y_iX_j+Y_i\dot X_j+\dot Y_jX_i+Y_j\dot X_i\quad(i<j).
\]
On the semistable locus $\Ext^2(F,F)=0$, so it is the smooth
classical sheaf stack.

Apply the stratification and shriek argument of
Proposition~\ref{prop:plane-derived-restriction} to this bound quiver.
For a stratum with descending weights $w_i$ and HN prefixes $\beta_t$,
the identical determinant calculation now gives
\[
 \operatorname{wt}(i^{\mathrm{QC},!}L_{\theta'})
 =\sum_t(w_t-w_{t+1})
   \{\theta'(\beta_t)+\chi'(\beta_t,\alpha'-\beta_t)\}<0.
\]
All prefixes have negative character, and the strict inequality is
Lemma~\ref{lem:mutation-box}. The finiteness, boundedness, affine
diagonal and quasi-smoothness hypotheses used there have just been
verified here. The same restriction theorem consequently identifies
derived global sections before and after removal of the unstable
strata. In degree zero it identifies $\mathcal B'_{\theta'}$ with
sections on the full semistable stack.

For a stable Jordan--H\"older factor of rank $s_j$, the dimension vector
is $(s_j/s)(n,2n,k)$. Its character is zero by
\eqref{eq:mutation-parameters}. Therefore every multiplicity-group
stabilizer acts trivially on the line, and
\cite[Theorem~10.3]{Alper} gives descent to the complete coarse space.
The character of inverse cohomology determinant is $(-e,a,c)$,
as also follows directly from~\eqref{eq:mutation-cohomology} and
the new presentation. This is the claimed line $\Theta_\sigma$.
\end{proof}

\subsection{The canonical map in the larger chamber}

\begin{proof}[Proof of Theorem~\ref{thm:mutation}]
First check that the old Gaeta boundary argument remains applicable.
For $u_0=k/s>0$ the new bound says $\mu=d/r>k(1+u_0)$.
The discriminant in~\eqref{eq:gaeta-discriminant}, evaluated at this
lower endpoint, is
\[
 \frac{k(k+3)}2+
 \left(k^2+\frac{3k}{2}-1\right)u_0+
 \frac{k^2u_0^2}{2}>2.
\]
Its constant term is at least two and the linear coefficient is at
least $3/2$; the expression increases with $\mu>0$.
Thus $\Delta(\sigma)>2>1+1/r$. All multiplicities $a,b,c$ are
positive and $r\ge2$. The proof of Proposition~\ref{prop:gaeta-hartogs}
uses precisely these conditions for the torsion-free incidence estimate,
the complete prioritary family and Lemma~\ref{lem:plane-prioritary-boundary}.
Its density and determinant arguments therefore give the same injection
\[
 j_{\rm old}:H^0(M_\sigma,\Theta_\rho)
                         \hookrightarrow\mathscr G_{\rm old}.
\]
Compose with Lemma~\ref{lem:mutation-castling} to obtain $j_{\rm new}$.

The product-amplitude and factorwise descent calculations
\eqref{eq:product-H2}, \eqref{eq:sigma-descent},
\eqref{eq:rho-descent} and \eqref{eq:external-determinant} require the
same two classes and $d>0$ and remain valid. They construct the actual
canonical theta tensor on the complete product. On a new presentation,
its two-term pushforward is
\[
 D\otimes H^1(F(-1))\longrightarrow
 (A\otimes H^1(F\otimes\Omega^1(1)))\oplus
 (C\otimes H^1(F)).
\]
In the fixed Euler bases this is exactly
\eqref{eq:mutation-determinant}. The alternating composition gives
$Z_{ij}=Y_iX_j$, including every relation in
\eqref{eq:mutation-six-relations}. Lemma~\ref{lem:mutation-castling}
also identifies this tensor with the old cohomological tensor on their
common stack, so the comparison is compatible with $j_{\rm new}$.

Let $u_{\rm new}:R'_{\theta'}\xrightarrow{\sim}
H^0(M_\rho,\Theta_\sigma)$ be the actual substitution and restriction
of Propositions~\ref{prop:mutation-raw} and
\ref{prop:mutation-sections}, and let
$\lambda_{\rm new}:(R'_{\theta'})^\vee\xrightarrow{\sim}
\mathscr G_{\rm new}$ be the coefficient pairing. Choose compatible
trivializations of the fixed one-dimensional determinant factors. Then
\[
 j_{\rm new}\circ\SD_{\rho,\sigma}
       =\lambda_{\rm new}\circ u_{\rm new}^{\vee}.
\]
Its right side is an isomorphism and $j_{\rm new}$ is injective.
It follows that $j_{\rm new}$ and then $\SD_{\rho,\sigma}$ are
isomorphisms.

Finally $a-b=\tau$, $n\tau=kc$, and
$a=d-\tau>\tau(n-1)$. Proposition~\ref{prop:nonzero} gives a nonzero
old covariant, and Proposition~\ref{prop:algebra-duality} makes
$\mathscr G_{\rm old}$ nonzero. Lemma~\ref{lem:mutation-castling}
and the new comparisons therefore prove that both moduli section spaces
are nonzero.
\end{proof}

\subsection{A certificate in the added range}\label{subsec:added-certificate}

For $(s,n,r,d)=(2,3,2,4)$ one has
$(k,q,\tau,a,b,c)=(1,1,1,3,2,3)$ and $d=4>3=qkn$.
Here $\sigma=(2,4H,3)$ has $c_2(\sigma)=13$.
Use the old raw variables in~\eqref{eq:universal-evaluation}, with
\[
 X_0=I_3,\quad X_1=\begin{pmatrix}0&0&0\\0&1&0\\0&0&2\end{pmatrix},
 \quad X_2=0,\qquad
 Y_0=(1\ 1\ 1),\quad Y_1=(0\ 1\ 2),\quad Y_2=0.
\]
The three relation residuals vanish entry by entry:
$Y_0X_1-Y_1X_0=(0\ 0\ 0)$,
$Y_0X_2-Y_2X_0=(0\ 0\ 0)$ and
$Y_1X_2-Y_2X_1=(0\ 0\ 0)$.
The nonzero lower blocks are
\[
 Z_{00}=(1\ 1\ 1),\qquad Z_{01}=(0\ 1\ 2),
 \qquad Z_{11}=(0\ 1\ 4).
\]
Choose the Gaeta coefficients
\[
 M_0=\begin{pmatrix}1&0&0\\0&1&0\end{pmatrix},\qquad
 M_1=M_2=0,
\]
and
\[
 Q_{00}=\begin{pmatrix}0&0&1\\0&0&0\\0&0&0\end{pmatrix},\quad
 Q_{01}=\begin{pmatrix}0&0&0\\0&0&1\\0&0&0\end{pmatrix},\quad
 Q_{11}=\begin{pmatrix}0&0&0\\0&0&0\\0&0&1\end{pmatrix},
\]
with $Q_{02}=Q_{12}=Q_{22}=0$. The quadratic coefficients refer to
the monomials $x_ix_j$ for $i\le j$, each taken once.
The complete evaluation matrix is
\[
 \begin{pmatrix}
 M_0\otimes X_0\\
 Q_{00}\otimes Z_{00}+Q_{01}\otimes Z_{01}+Q_{11}\otimes Z_{11}
 \end{pmatrix}
 =
 \left(\begin{array}{rrrrrrrrr}
 1&0&0&0&0&0&0&0&0\\
 0&1&0&0&0&0&0&0&0\\
 0&0&1&0&0&0&0&0&0\\
 0&0&0&1&0&0&0&0&0\\
 0&0&0&0&1&0&0&0&0\\
 0&0&0&0&0&1&0&0&0\\
 0&0&0&0&0&0&1&1&1\\
 0&0&0&0&0&0&0&1&2\\
 0&0&0&0&0&0&0&1&4
 \end{array}\right).
\]
Its determinant is
$\det(I_6)\det\left(\begin{smallmatrix}1&1&1\\0&1&2\\0&1&4\end{smallmatrix}\right)
=4-2=2$. Nonvanishing of this polynomial and density of the stable
Gaeta open give a stable presentation where it remains nonzero. The
section and tensor comparisons identify the resulting theta section.
Appendix~\ref{app:castled-certificate} gives the corresponding
$21\times21$ matrix after the Euler change of presentation.

\section{Determinant positivity on a surface}\label{sec:positivity}

We begin with a sufficient discriminant bound for determinant positivity. All numerical intersections are
taken on the surface. If $v$ has positive rank $r$, put
\[
 \Delta(v)=\frac{c_1(v)^2}{2r^2}-\frac{\ch_2(v)}r.
\]
The determinant convention throughout this paper is the inverse determinant
of cohomology.

\begin{theorem}\label{thm:general-positivity}
Let $X$ be a smooth complex projective surface, $H$ an integral ample divisor,
and $u$ the numerical class of a pure one-dimensional sheaf, with
$c_1(u)=D\ne0$. Suppose that the Simpson moduli space $N=M_H(u)$ is nonempty.
Let $v\in K(X)$ have rank $r>0$, and suppose that
\[
 \frac{c_1(v)}r=\mu H,\qquad \chi(v\otimes u)=0.
\]
The inverse determinant line $\lambda_v$ descends to $N$. It is ample if
\begin{equation}\label{eq:general-threshold}
 \Delta(v)>\chi(\mathcal O_X)-\frac{K_X^2}{8}
                  +\frac{(H D)^2}{8H^2},
\end{equation}
and it is nef if equality holds.
If $c_1(v)=0$, $\chi(u)=0$, and $D$ is nef, the strict sufficient bound can be
replaced by
\begin{equation}\label{eq:intrinsic-threshold}
 \Delta(v)>\chi(\mathcal O_X)+\frac{D^2-K_X^2}{8};
\end{equation}
equality in this last bound implies nefness.
\end{theorem}

Write $\mathfrak N$ for the stack of semistable sheaves of class $u$,
$\mathcal F$ for its universal family, and
$p:X\times\mathfrak N\to\mathfrak N$ for the projection.
The determinant line on $N$ is obtained by descent from $\mathfrak N$.

\begin{proof}
Write $e=\chi(u)$ and $h=HD>0$. Orthogonality says $e+\mu h=0$.
For every stable Jordan--H\"older factor $F_i$ of a semistable sheaf of class
$u$, equality of reduced Hilbert polynomials gives
$\chi(F_i)/(Hc_1(F_i))=e/h$. Consequently
\[
 \chi(v\otimes F_i)
 =r\chi(F_i)+c_1(v)c_1(F_i)=0.
\]
Every multiplicity factor in the stabilizer therefore acts trivially on
the determinant line. The GIT descent criterion gives $\lambda_v$ on $N$.

Set
\[
 B=\frac{K_X}{2}-\mu H,\qquad
 Z_\alpha(E)=-\ch_2^B(E)+\frac{\alpha^2H^2}{2}\rk(E)
                    +i\alpha H\ch_1^B(E),\qquad \alpha>0,
\]
where $\ch^B=e^{-B}\ch$. For a torsion-free sheaf $E$, put
$\mu_H(E)=Hc_1(E)/\rk(E)$. Let $\mathcal T_B$ be the extension-closed
category generated by torsion sheaves and slope-semistable torsion-free
sheaves with $\mu_H>HB$, and let $\mathcal F_B$ be the extension-closed
category generated by slope-semistable torsion-free sheaves with
$\mu_H\le HB$. The tilt heart is
$\Coh^B(X)=\langle\mathcal F_B[1],\mathcal T_B\rangle_{\rm ext}$.
We use the geometric stability condition with this heart and charge
$Z_\alpha$. Its existence and the inequality
\begin{equation}\label{eq:projected-bogomolov}
 (H\ch_1^B(E))^2-2H^2\rk(E)\ch_2^B(E)\ge0
\end{equation}
for semistable objects are the surface results
\cite[Theorems 6.10 and 6.13]{MS}.
The tilt heart is independent of $\alpha$. In particular
$Z_\alpha(u)=i\alpha h$.
The uniform large-volume identification with ordinary Simpson
semistability is \cite[Proposition 6.3]{BertramMartinez}.
Its assertion is for a whole fixed numerical class, including $e=0$.
Indeed, their vector is $(1,-B,-\tau)$ with
$\tau=(\alpha^2H^2-B^2)/2$. Its charge has the same real part as
$Z_\alpha$ and imaginary part $H\ch_1^B$; multiplication of that
imaginary part by $\alpha>0$ preserves all phase comparisons.

Consider a first changing wall for a Simpson-semistable sheaf $F$ as
$\alpha$ decreases from large volume. Choose a same-phase semistable
subobject $U$ and semistable quotient $V$. The cohomology sequence for
$0\to U\to F\to V\to0$ in the tilt heart gives $H^{-1}(U)=0$, so $U$ is
a sheaf. If $\rk(U)=0$, the torsion-free sheaf $H^{-1}(V)$ injects into
$U$ and hence vanishes. Thus $U$ is an ordinary subsheaf of $F$, is pure,
and the comparison is precisely
\[
 \chi(U)+\mu Hc_1(U)\le0.
\]
This comparison is independent of $\alpha$. Thus a changing
wall has $s=\rk(U)>0$ and $\rk(V)=-s$. Put
$x=H\ch_1^B(U)$. The two imaginary parts are positive, so $0<x<h$.
Both real parts vanish at the wall. Applying
\eqref{eq:projected-bogomolov} to the two factors gives
\[
 x^2\ge\alpha^2(H^2)^2s^2,\qquad
 (h-x)^2\ge\alpha^2(H^2)^2s^2.
\]
Hence every such wall satisfies
\begin{equation}\label{eq:general-wall}
 \alpha\le\frac{h}{2H^2s}\le\frac{h}{2H^2}=:\alpha_0.
\end{equation}
All Simpson-semistable sheaves of class $u$ remain semistable for
$\alpha>\alpha_0$.

Choose $\alpha$ by
\begin{equation}\label{eq:alpha-delta}
 \alpha^2H^2=2\Delta(v)+\frac{K_X^2}{4}-2\chi(\mathcal O_X).
\end{equation}
For any class $E\in K(X)$, Riemann--Roch gives
\begin{align*}
 \frac{\chi(v\otimes E)}r
 &=\ch_2(E)+\left(\mu H-\frac{K_X}{2}\right)c_1(E)\\
 &\quad+\rk(E)\left(\chi(\mathcal O_X)
                    -\frac{\mu HK_X}{2}+\frac{\ch_2(v)}r\right).
\end{align*}
On the other hand,
\begin{align*}
 \Re Z_\alpha(E)
 &=-\ch_2(E)+Bc_1(E)
       +\frac{\alpha^2H^2-B^2}{2}\rk(E),\\
 \frac{\alpha^2H^2-B^2}{2}
 &=-\chi(\mathcal O_X)+\frac{\mu HK_X}{2}
                                      -\frac{\ch_2(v)}r.
\end{align*}
Thus the exact identity is
\begin{equation}\label{eq:actual-det-normalization}
 \Re Z_\alpha(E)=-\frac{\chi(v\otimes E)}r.
\end{equation}

For a family $\mathcal F$ on $X\times T$, with $T$ a smooth projective
curve, let $p_X:X\times T\to X$ and $p_T:X\times T\to T$ be the
projections, and write $E=R(p_X)_*\mathcal F$. The virtual rank of
$R(p_T)_*(\mathcal F\otimes p_X^*v)$ is zero. Riemann--Roch on $T$ and
the projection formula therefore give
\[
 \deg_T\lambda_v=-\chi(v\otimes E).
\]
The Bayer--Macr\`i positivity lemma
\cite[Theorem 1.1 and Lemma 3.3]{BayerMacri} says that
\[
 \ell_\alpha(T)=\Im\frac{-Z_\alpha(E)}{Z_\alpha(u)}
               =\frac{\Re Z_\alpha(E)}{\alpha h}
               =\frac{\deg_T\lambda_v}{r\alpha h}
\]
is nonnegative.
It applies to the coarse moduli space as follows. After a finite extension
of the function field of any integral coarse curve, its generic point
has a representative family. Normalize the curve in that extension,
spread the family, and use semistable reduction at the finitely many
missing discrete valuation rings. The resulting coarse morphism agrees
with the original cover by separatedness. Degrees multiply by the degree
of the cover. Hence the same nonnegativity holds on every coarse curve.
Taking limits at $\alpha_0$ gives a nef boundary class.

For ampleness we combine the nef bound with the GIT polarization,
as in \cite[Section 4]{BertramMartinez}. Put
$p(j)=hj+e$. For $\ell\gg m\gg0$ sufficiently divisible, Simpson's
ample GIT line is the descent of a positive power of the scalar-neutral
line
\begin{equation}\label{eq:git-line-general}
 (\det Rp_*\mathcal F(\ell H))^{p(m)}
 (\det Rp_*\mathcal F(mH))^{-p(\ell)}.
\end{equation}
See \cite[Theorem 1.21]{Simpson} and the explicit formulation in
\cite[Section 4.2 and Theorem 4.4]{Hoskins}.
For $e=0$ this construction is \cite[Proposition 3.0.4]{YuanDeterminant}.
It is the inverse determinant associated to
\[
 w=p(\ell)[\mathcal O(mH)]-p(m)[\mathcal O(\ell H)].
\]
Expanding its character gives
\begin{align*}
 \rk(w)&=h(\ell-m),\quad c_1(w)=-e(\ell-m)H,\\
 \ch_2(w)&=-\frac{\ell-m}{2}
                 \{hm\ell+e(m+\ell)\}H^2.
\end{align*}
Thus $c_1(w)/\rk(w)=\mu H$, and
\[
 \Delta(w)=\frac{\mu^2H^2}{2}
       +\frac{H^2}{2}\left(m\ell+\frac eh(m+\ell)\right)
       \longrightarrow+\infty.
\]
After division by the rank, the numerical determinant class depends
affinely on $\Delta$, all other components being fixed. Along this line
we extend the determinant homomorphism linearly to real numerical
$K$-classes; this also defines the nef boundary class when its
discriminant is not represented by an integral $K$-class.
A class strictly beyond the
nef boundary is a positive convex combination of that boundary and one
of these ample classes with larger $\Delta$. The sum of an ample real
class and a nef real class is ample. This proves the strict assertion.

Finally, if $c_1(v)=0$ and $\chi(u)=0$, the stability condition for a pure
subsheaf is simply $\chi(G)\le0$, independent of the polarization. Let
$H_\varepsilon=D+\varepsilon A$ for an ample $A$ and positive rational
$\varepsilon$, clearing denominators when necessary. The determinant
class and the Simpson moduli problem remain the same, and
\[
 \lim_{\varepsilon\downarrow0}
 \frac{(H_\varepsilon D)^2}{H_\varepsilon^2}=D^2.
\]
For $D^2=0$, the quotient is
$\varepsilon^2(AD)^2/(2\varepsilon AD+\varepsilon^2A^2)$ and tends to zero;
for $D^2>0$ the limit is immediate. Strictness in
\eqref{eq:intrinsic-threshold} therefore implies ampleness for a sufficiently
small $\varepsilon$. To justify the equality case explicitly, choose a
closed point $x\in X$ and replace $v$ by the rational $K$-class
$v_\delta=v-r\delta[\mathcal O_x]$ for $\delta>0$ rational. It has the
same rank and first Chern class, remains orthogonal to $u$, and satisfies
$\Delta(v_\delta)=\Delta(v)+\delta$. Clearing denominators, the strict
case shows that its numerical determinant class is ample. These classes
converge to $\lambda_v$ as $\delta\downarrow0$, so $\lambda_v$ is nef.
\end{proof}

\section{The sharp threshold in degree one}\label{sec:degree-one}

Let $X$ be a smooth del Pezzo surface with $A=-K_X$ and $A^2=1$.
For $k\ge1$ set
\[
 N_k=M_A(0,kA,\chi=0),\qquad h:N_k\longrightarrow|kA|,
 \qquad P=h^*\mathcal O_{|kA|}(1),\qquad
 \Theta=(\det Rp_*\mathcal F)^{-1}.
\]
Here $\mathfrak N_k$ is the moduli stack, $\mathcal F$ its universal
family, and $p:X\times\mathfrak N_k\to\mathfrak N_k$ the projection. The argument above shows that $\Theta$ descends to the entire
coarse moduli space. We write line bundles additively when discussing
their numerical classes.

We prove Theorem~\ref{thm:sharp-positivity}, including its statements
on reducible and nonreduced supports.

\subsection{An integral improvement of the wall bound}

The Chern character of a sheaf in $N_k$ is $(0,kA,-k/2)$.
Take $B=-A/2$ and $\omega=\alpha A$. Thus
\begin{equation}\label{eq:degree-one-charge}
 Z_\alpha(E)=-\ch_2^B(E)+\frac{\alpha^2}{2}\rk(E)
                   +i\alpha A\ch_1^B(E),\qquad
 Z_\alpha(F)=i\alpha k.
\end{equation}
The large-volume result used above applies to this ray. In the notation
of \cite[Proposition 6.3]{BertramMartinez}, its real parameter is
$\tau=\alpha^2/2-1/8$. Rescaling the imaginary part by a positive number
preserves the ordering of phases. Starting in its large-volume range $\tau>0$, we follow the same ray
through the positive values of $\alpha$ in \eqref{eq:degree-one-charge}.

At a changing wall the factors from the preceding proof have ranks $s$
and $-s$, where $s\ge1$. Set $x=A\ch_1^B(U)$. The two Bogomolov
inequalities and the integral lattice give, respectively,
\begin{equation}\label{eq:lattice-wall}
 \alpha s\le x,\qquad \alpha s\le k-x,
 \qquad x=Ac_1(U)+\frac s2\in\mathbb Z+\frac s2.
\end{equation}
The closest this lattice can come to $k/2$ has distance zero if $k-s$ is
even, and $1/2$ if $k-s$ is odd. Therefore
\[
 \alpha\le\frac{k-\epsilon_{k,s}}{2s},\qquad
 \epsilon_{k,s}=\begin{cases}0&k-s\text{ even},\\1&k-s\text{ odd}.
                         \end{cases}
\]
For $s=1$ the bound is $k/2$ for odd $k$, and $(k-1)/2$ for even $k$.
For $s\ge2$ it is at most $k/4$. If $k=2a+1$, then
$k/4\le a+1/2$; if $k=2a$ with $a\ge1$, then
$k/4=a/2\le a-1/2$. Consequently every changing wall satisfies
\begin{equation}\label{eq:sharp-radius}
 \alpha\le R_k:=\left\lceil\frac k2\right\rceil-\frac12.
\end{equation}
Every Simpson-semistable sheaf of this class remains semistable for $\alpha>R_k$.
The nef class at the endpoint will be obtained by a limit.

\subsection{The determinant class and ampleness}

Let $\mathcal F$ be a family over a smooth projective curve $T$ and
$E=R(p_X)_*\mathcal F$. Then
\begin{equation}\label{eq:support-degree}
 \deg_T\Theta=-\chi(E),\qquad \deg_TP=\rk(E).
\end{equation}
The support identity is \cite[Proposition 3.0.3]{YuanDeterminant},
which attributes it to Le Potier. We include the degree calculation.
The first equality follows from the zero virtual rank of
$R(p_T)_*\mathcal F$ and Riemann--Roch on $T$. To check the sign in the
second, flatness over $T$ and purity of the fibers make $\mathcal F$ a
Cohen--Macaulay sheaf of codimension one on $X\times T$. It therefore
has a local equal-rank resolution by vector bundles. The determinant
of its differential cuts out the relative Fitting support. Restricting
to $\{x\}\times T$ for a general point $x\in X$ shows that
$\det R(p_T)_*(\mathcal F\otimes^{\mathbf L}p_X^*\mathcal O_x)$ has the
degree of the support hyperplane. The complex on $T$ has virtual rank
zero, so its determinant degree equals its Euler characteristic.
Derived base change identifies this Euler characteristic with that of
$E\otimes^{\mathbf L}\mathcal O_x$, namely $\rk(E)$.
Thus the inverse point determinant has numerical class $-P$.

Since $\chi(\mathcal O_X)=1$ and $K_X=-A$, Riemann--Roch and twisting give
\begin{align*}
 \chi(E)&=\rk(E)+\frac12Ac_1(E)+\ch_2(E),\\
 \ch_2^{-A/2}(E)&=\ch_2(E)+\frac12Ac_1(E)+\frac18\rk(E),\\
 \Re Z_\alpha(E)&=-\chi(E)
                         +\left(\frac78+\frac{\alpha^2}{2}\right)\rk(E).
\end{align*}
The positivity lemma therefore gives the nef class
\begin{equation}\label{eq:bm-degree-one}
 \frac1{\alpha k}
        \left(\Theta+\left(\frac78+\frac{\alpha^2}{2}\right)P\right)
       \quad(\alpha>R_k)
\end{equation}
on the coarse space. The curve-lifting argument in the proof of
Theorem~\ref{thm:general-positivity} applies without a universal coarse
family. Put $q=\lceil k/2\rceil$. The endpoint computation is
\begin{equation}\label{eq:nu-certificate}
 \frac78+\frac12\left(q-\frac12\right)^2
 =\frac78+\frac{q^2}{2}-\frac q2+\frac18
 =1+\frac{q(q-1)}2=\nu_k.
\end{equation}
Closedness of the nef cone proves that $\Theta+\nu_kP$ is nef.

For this ray, the GIT calculation of
\cite[Proposition 3.0.4]{YuanDeterminant} reads as follows. With
$\ell\gg m\gg0$ divisible by a fixed very ample multiple of $A$, the
Hilbert polynomial is $p(j)=kj$. The line
\[
 (\det Rp_*\mathcal F(\ell A))^{km}
 (\det Rp_*\mathcal F(mA))^{-k\ell}
\]
has ample descent. On the Quot presentation the second determinant is a
constant determinant of the space of generators, trivial for its special
linear group; the line is a positive power of the Grassmannian GIT line.
It is the inverse determinant of $ku$, where
\begin{align*}
 u&=\ell[\mathcal O(mA)]-m[\mathcal O(\ell A)],\\
 \rk(u)&=\ell-m,\qquad c_1(u)=\ell m A-m\ell A=0,\\
 \ch_2(u)&=\frac{\ell m^2-m\ell^2}{2}
                =-\frac{m\ell(\ell-m)}2.
\end{align*}
By \eqref{eq:support-degree}, the inverse determinant associated to $u$
has class
\[
 (\ell-m)\Theta+\frac{m\ell(\ell-m)}2P.
\]
The displayed GIT line is its $k$th power.
In particular $\Theta+MP$ is ample for arbitrarily large
$M=m\ell/2$. For any real $t>\nu_k$, choose such an $M>t$ and write
\begin{equation}\label{eq:ample-convexity}
 \Theta+tP
 =\frac{t-\nu_k}{M-\nu_k}(\Theta+MP)
       +\frac{M-t}{M-\nu_k}(\Theta+\nu_kP).
\end{equation}
This is an ample real class plus a nef real class, hence is ample.
This proves sufficiency in both assertions of the theorem.

\subsection{Subsheaves on arbitrary divisors}

We give a lemma that keeps the sharpness argument valid on all supports.

\begin{lemma}\label{lem:subcurve}
Let $C$ be an effective Cartier divisor on a smooth surface and $L$ a line
bundle. If $G\subset\mathcal O_C(L)$ is a nonzero pure subsheaf with
generic support cycle $D\le C$, then
\[
 G\subset\mathcal O_D(L-(C-D)),
\]
and the quotient is zero-dimensional.
\end{lemma}

\begin{proof}
At the generic point of a component of multiplicity $m$ in $C$, the
ambient local ring is a discrete valuation ring and $\mathcal O_C$ is
its quotient by $(t^m)$. A submodule of generic length $d$ is the ideal
$(t^{m-d})/(t^m)$. Its image in $\mathcal O_{C-D}$ is zero. Globally the
image of $G$ in $\mathcal O_{C-D}(L)$ is therefore zero-dimensional; that
target is pure, so the image is zero. The exact divisor sequence identifies
the kernel of restriction with $\mathcal O_D(L-(C-D))$. The generic lengths
are equal, hence its quotient by $G$ is zero-dimensional. 
\end{proof}

On our degree-one del Pezzo surface,
\begin{equation}\label{eq:rr-test}
 \chi(\mathcal O_X(tA))=1+\frac{t(t+1)}2,\qquad
 \chi(\mathcal O_D(L))=LD-\frac{D^2+K_XD}{2}.
\end{equation}
If $C\in|kA|$, $0<D<C$, and $x=AD$, then $x$ is an integer in
$[1,k-1]$. Hodge index gives $D^2\le x^2$, and hence
\begin{equation}\label{eq:intersection-test}
 D(C-D)=kx-D^2\ge x(k-x)>0.
\end{equation}
Substituting $L=aA-(C-D)$ into \eqref{eq:rr-test} gives the useful
identity
\begin{equation}\label{eq:subcurve-euler}
 \chi(\mathcal O_D(aA-(C-D)))
       =\frac{(2a+1-k)x-D(C-D)}2.
\end{equation}

\subsection{The two sharp test families}

Suppose first that $k=2a+1$. For every $C\in|kA|$, put
$F_C=\mathcal O_C(aA)$. Formula \eqref{eq:rr-test} gives
$\chi(F_C)=0$. If $G\subset F_C$ has proper generic support $D$, the
lemma and \eqref{eq:subcurve-euler} give
\[
 \chi(G)\le-\frac{D(C-D)}2<0.
\]
If $G$ has full generic support and is proper, its quotient has positive
finite length, so again $\chi(G)<0$. Every $F_C$ is therefore stable.
The universal divisor gives the flat family
\begin{equation}\label{eq:odd-family}
 0\longrightarrow\mathcal O_X(-(a+1)A)\boxtimes\mathcal O(-1)
 \longrightarrow\mathcal O_X(aA)\boxtimes\mathcal O
 \longrightarrow\mathcal F\longrightarrow0
\end{equation}
on $X\times|kA|$. Taking the inverse determinant in this sequence gives
\begin{align*}
 \Theta|_{|kA|}
 &=\mathcal O\bigl(-\chi(\mathcal O_X(-(a+1)A))\bigr)\\
 &=\mathcal O\left(-1-\frac{a(a+1)}2\right)
   =\mathcal O(-\nu_k),\qquad P|_{|kA|}=\mathcal O(1).
\end{align*}
The linear system contains a line, including for $k=1$, when it is the
anticanonical pencil.

Now let $k=2a$ with $a\ge1$. Fix any zero-dimensional subscheme
$Z\subset X$ of length $a$, and set $B_Z=|I_Z(kA)|$.
For $C\in B_Z$ put $F_C=I_{Z,C}(aA)$.
It is pure as a subsheaf of $\mathcal O_C(aA)$, and
\[
 \chi(F_C)=\chi(\mathcal O_C(aA))-a=a-a=0.
\]
For a subsheaf with proper generic support $D$, the lemma gives
\[
 \chi(G)\le\frac{x-D(C-D)}2
       \le\frac{x(1-k+x)}2\le0.
\]
For a proper subsheaf with full generic support, the finite nonzero
quotient instead gives $\chi(G)<0$. Thus all the $F_C$ are semistable.
The family has the presentation
\begin{equation}\label{eq:even-family}
 0\longrightarrow\mathcal O_X(-aA)\boxtimes\mathcal O_{B_Z}(-1)
 \longrightarrow I_Z(aA)\boxtimes\mathcal O_{B_Z}
 \longrightarrow\mathcal F\longrightarrow0.
\end{equation}
The first map is injective on every fiber: it is multiplication by a
nonzero equation of $C$ into the torsion-free sheaf $I_Z(aA)$.
Both left-hand terms are flat over $B_Z$, so the fiberwise injectivity
criterion proves flatness of the quotient.
Kodaira vanishing and \eqref{eq:rr-test} give
\[
 \dim B_Z\ge h^0(\mathcal O_X(kA))-a-1
              =\frac{k(k+1)}2-a=2a^2\ge2.
\]
Hence $B_Z$ contains a line. Taking determinants in
\eqref{eq:even-family} gives
\[
 \Theta|_{B_Z}=\mathcal O\left(-1-\frac{a(a-1)}2\right)
                  =\mathcal O(-\nu_k),\qquad P|_{B_Z}=\mathcal O(1).
\]

In both parity cases the moduli map on a parameter line is nonconstant:
its composition with $h$ is the original inclusion into $|kA|$.
The degree of $\Theta^rP^n$ on that line is exactly
\begin{equation}\label{eq:sharp-test-degree}
 n-r\nu_k.
\end{equation}
A negative degree excludes nefness, and a zero degree on this
nonconstant curve excludes ampleness. Together with
\eqref{eq:ample-convexity}, this proves Theorem~\ref{thm:sharp-positivity}.
\qed

\begin{remark}
For $k=1,2,3,4,5,6,7,8$ the thresholds $\nu_k$ are respectively
$1,1,2,2,4,4,7,7$. For odd $k$ the value is
$1+(k^2-1)/8$, agreeing with the intrinsic sufficient bound in
Theorem~\ref{thm:general-positivity}. For even $k$ the lattice condition
improves it to $1+k(k-2)/8$. 
\end{remark}

\appendix
\section{Exact calculation certificates}\label{app:certificate}

All computations in this appendix use integer or rational arithmetic.

\subsection{The window polynomial}

For $\alpha=(n,n,k)$ and $\beta=(x,y,z)$ the Euler expression is
\[
 C=x(n-x)+y(n-y)+z(k-z)
                     -3x(n-y)-3y(k-z)+3x(k-z).
\]
If $y=x$, direct expansion gives
\begin{align*}
 C-(kx-nz)
 &=x^2-z^2-(n+k)x+(n+k)z\\
 &=-(x-z)(n+k-x-z).
\end{align*}
If $y=x-h$, the complete polynomial is
\[
 C=-h^2+3hk-hn-hx-3hz+kz-nx+x^2-z^2.
\]
Put $D=k(n-1)h+kx-nz$ and $F=C-D$. Then
\begin{align*}
 F={}&x^2-(h+k+n)x-h^2-hkn+4hk-hn\\
     &\hspace{18mm}-3hz+kz+nz-z^2,\\
 F(h,h,z)={}&-h^2-hkn+3hk-2hn-3hz+kz+nz-z^2,\\
 F(n,h,z)={}&-h^2-hkn+4hk-2hn-3hz-kn+kz+nz-z^2,\\
 F(1,1,z)={}&-kn+kz+3k+nz-2n-z^2-3z-1.
\end{align*}
Subtracting these expressions gives
\begin{align*}
 F(n,h,z)-F(h,h,z)&=k(h-n),\\
 F(h,h,z)-F(1,1,z)
   &=-(h-1)\{h+k(n-3)+2n+3z+1\}.
\end{align*}
Finally, $n=s+k$ and $z=k-t$ give
\[
 F(1,1,k-t)=-2n-1+t(3-s-t).
\]
For the discriminant computation put $u=k/s>0$. The endpoint expansion is
\begin{align*}
 &\frac{(k+(k+1)u)^2+3(k+(k+1)u)}2-u\\
 &\hspace{8mm}=\frac{k(k+3)}2
           +\frac{2k^2+5k+1}{2}u+\frac{(k+1)^2}{2}u^2.
\end{align*}
The dimension balance is the identity
\[
 (b+qk)n-bn-(qn)k=0.
\]
These are polynomial identities in the indicated symbols. Their use as
inequalities, including the integrality of $t$, is proved in the main text.

\subsection{A nonzero example with two positive ranks}

Take $(s,n,r,d)=(2,3,2,5)$. Then
\[
 k=1,\quad q=1,\quad \tau=1,\quad (a,b,c)=(4,3,3),
 \quad d=5>4=qk(n+1).
\]
On the relation side choose
\[
 X_0=I_3,\quad X_1=\begin{pmatrix}0&0&0\\0&1&0\\0&0&2\end{pmatrix},
 \quad X_2=0,\quad Y_0=(1\ 1\ 1),\quad Y_1=(0\ 1\ 2),\quad Y_2=0.
\]
All three relations vanish: $Y_0X_1=Y_1X_0=(0\ 1\ 2)$,
$Y_0X_2=Y_2X_0=0$, and $Y_1X_2=Y_2X_1=0$.
The nonzero quadratic matrices are
\[
 Z_{00}=(1\ 1\ 1),\qquad Z_{01}=(0\ 1\ 2),
 \qquad Z_{11}=(0\ 1\ 4).
\]
For the Gaeta coefficients take
\[
 M_0=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&0&1&0\end{pmatrix},
 \qquad M_1=M_2=0,
\]
and
\[
 Q_{00}=\begin{pmatrix}0&0&0&1\\0&0&0&0\\0&0&0&0\end{pmatrix},\quad
 Q_{01}=\begin{pmatrix}0&0&0&0\\0&0&0&1\\0&0&0&0\end{pmatrix},\quad
 Q_{11}=\begin{pmatrix}0&0&0&0\\0&0&0&0\\0&0&0&1\end{pmatrix},
\]
with the other $Q_{ij}$ zero. The coefficients use the monomials
$x_ix_j$ for $i\le j$, each taken once.
The universal square matrix is
\[
 \begin{pmatrix}
 M_0\otimes X_0\\
 Q_{00}\otimes Z_{00}+Q_{01}\otimes Z_{01}+Q_{11}\otimes Z_{11}
 \end{pmatrix}
 =
 \left(\begin{array}{rrrrrrrrrrrr}
 1&0&0&0&0&0&0&0&0&0&0&0\\
 0&1&0&0&0&0&0&0&0&0&0&0\\
 0&0&1&0&0&0&0&0&0&0&0&0\\
 0&0&0&1&0&0&0&0&0&0&0&0\\
 0&0&0&0&1&0&0&0&0&0&0&0\\
 0&0&0&0&0&1&0&0&0&0&0&0\\
 0&0&0&0&0&0&1&0&0&0&0&0\\
 0&0&0&0&0&0&0&1&0&0&0&0\\
 0&0&0&0&0&0&0&0&1&0&0&0\\
 0&0&0&0&0&0&0&0&0&1&1&1\\
 0&0&0&0&0&0&0&0&0&0&1&2\\
 0&0&0&0&0&0&0&0&0&0&1&4\\
 \end{array}\right).
\]
Its determinant is
\[
 \det(I_9)\det\begin{pmatrix}1&1&1\\0&1&2\\0&1&4\end{pmatrix}
 =1(4-2)=2.
\]
Nonvanishing of this determinant and density of the stable Gaeta open
give a stable presentation where it is nonzero. The section comparison
identifies the resulting theta section.

\subsection{The degree-one parity calculation}

Write $k=2a+1$ or $k=2a$. Every quantity used for the boundary and its
test curve is displayed in the following table:
\[
\begin{array}{c|c|c|c}
 k&R_k&\frac78+\frac{R_k^2}{2}&\chi(\text{left surface term})\\\hline
 2a+1&a+\frac12&1+\frac{a(a+1)}2&
       \chi(\mathcal O_X(-(a+1)A))=1+\frac{a(a+1)}2\\[2pt]
 2a&a-\frac12&1+\frac{a(a-1)}2&
       \chi(\mathcal O_X(-aA))=1+\frac{a(a-1)}2
\end{array}
\]
For the even family,
$k(k+1)/2-a=(2a)(2a+1)/2-a=2a^2$.
For both families, $\deg\Theta=-\nu_k$, $\deg P=1$, and hence
$\deg(\Theta^rP^n)=n-r\nu_k$.

\subsection{The Euler change of the determinant}\label{app:castled-certificate}

Take $(s,n,r,d)=(2,3,2,4)$ and put
\[
 I=\begin{pmatrix}1&0&0\\0&1&0\\0&0&1\end{pmatrix},\qquad
 P=\begin{pmatrix}0&0&0\\0&1&0\\0&0&2\end{pmatrix},\qquad
 Y=(1\ 1\ 1),\qquad YP=(0\ 1\ 2).
\]
The old relation matrices are
\[
 (X_0,X_1,X_2)=(I,P,0),\qquad
 (Y_0,Y_1,Y_2)=(Y,YP,0).
\]
The old presentation has $(a,b,c)=(3,2,3)$, with
\[
 M_0=\begin{pmatrix}1&0&0\\0&1&0\end{pmatrix},\quad M_1=M_2=0,
 \qquad Q_{00}=E_{13},\quad Q_{01}=E_{23},\quad Q_{11}=E_{33},
\]
and $Q_{02}=Q_{12}=Q_{22}=0$. Here $E_{ij}$ denotes the $3\times3$
matrix with entry $1$ in position $(i,j)$ and zero elsewhere.
These are the coefficients of the $9\times9$ example in
Section~\ref{subsec:added-certificate}; they give
\[
 D_{\mathrm{old}}=I_6\oplus
 \begin{pmatrix}1&1&1\\0&1&2\\0&1&4\end{pmatrix},
 \qquad \det D_{\mathrm{old}}=2.
\]

For the Euler sequence use
\[
 i=\begin{pmatrix}x_0\\x_1\\x_2\end{pmatrix},\qquad
 q_0=(0,-x_2,x_1),\quad q_1=(x_2,0,-x_0),\quad q_2=(-x_1,x_0,0).
\]
Each $q_j i$ is zero, so $q_j$ descends to a map
$\Omega^1(1)\to\mathcal O$, denoted by the same symbol.
The composition matrix is
\[
 (q_i p_j)_{0\le i,j\le2}=
 \begin{pmatrix}0&-x_2&x_1\\x_2&0&-x_0\\-x_1&x_0&0\end{pmatrix},
\]
where $p_j$ is the image of the $j$th standard summand under the Euler
quotient map. On the three-dimensional old cohomology spaces the Euler
inclusion and quotient are
\[
 i_{\mathrm{coh}}=\begin{pmatrix}I\\P\\0\end{pmatrix},\qquad
 \pi_{\mathrm{coh}}=\begin{pmatrix}-P&I&0\\0&0&I\end{pmatrix}.
\]
Their product is zero and their ranks are $3$ and $6$. The new source
is the old $E_1=H^1(F(-1))$; $X_0=I$ identifies its chosen basis with
that of the old $E_0$. The quotient coordinates are $(v_1-Pv_0,v_2)$ for
$(v_0,v_1,v_2)\in E_1^{\oplus3}$. In the quotient
basis determined by $\pi_{\mathrm{coh}}$, the new matrices are
\[
 X'_0=\begin{pmatrix}-P\\0\end{pmatrix},\quad
 X'_1=\begin{pmatrix}I\\0\end{pmatrix},\quad
 X'_2=\begin{pmatrix}0\\I\end{pmatrix}.
\]
\[
 Y'_0=(0\ \ YP),\quad Y'_1=(0\ \ {-Y}),\quad Y'_2=(Y\ \ 0).
\]
For example $Y'_0\pi_{\mathrm{coh}}=(0\ 0\ YP)$,
$Y'_1\pi_{\mathrm{coh}}=(0\ 0\ {-Y})$, and
$Y'_2\pi_{\mathrm{coh}}=(-YP\ Y\ 0)$, which are the three maps induced
by $q_0,q_1,q_2$. All six relations are
\begin{align*}
 Y'_0X'_0&=0,&Y'_1X'_1&=0,&Y'_2X'_2&=0,\\
 Y'_0X'_1+Y'_1X'_0&=0+0=0,\\
 Y'_0X'_2+Y'_2X'_0&=YP-YP=0,\\
 Y'_1X'_2+Y'_2X'_1&=-Y+Y=0.
\end{align*}
Consequently
\[
 Z'_{01}=0,\qquad Z'_{02}=YP,\qquad Z'_{12}=-Y.
\]

Let $(a_1,a_2,a_3)$ be the old source basis and $(w_0,w_1,w_2)$ the
Euler coefficient basis. Order $A\otimes W$ by the three $w$-blocks,
with $a_1,a_2,a_3$ inside each block. The coefficient map is
$m=(M_0\ 0\ 0)$, and its kernel has ordered basis
\[
 (a_3w_0,a_1w_1,a_2w_1,a_3w_1,a_1w_2,a_2w_2,a_3w_2).
\]
For the kernel inclusion the three $3\times7$ blocks are
\[
 M'_0=\begin{pmatrix}
 0&0&0&0&0&0&0\\0&0&0&0&0&0&0\\1&0&0&0&0&0&0
 \end{pmatrix},\quad
 M'_1=\begin{pmatrix}
 0&1&0&0&0&0&0\\0&0&1&0&0&0&0\\0&0&0&1&0&0&0
 \end{pmatrix}.
\]
\[
 M'_2=\begin{pmatrix}
 0&0&0&0&1&0&0\\0&0&0&0&0&1&0\\0&0&0&0&0&0&1
 \end{pmatrix}.
\]
Choose the lift
\[
 L=(x_0Q_{00}+x_1Q_{01}\ \ x_1Q_{11}\ \ 0).
\]
Set $i_A=\left(\begin{smallmatrix}x_0I\\x_1I\\x_2I\end{smallmatrix}\right)$. Then
\[
 Li_A=x_0^2Q_{00}+x_0x_1Q_{01}+x_1^2Q_{11}=Q.
\]
Restricting $-L$ to the displayed kernel and using the
three skew labels $(-x_2,x_1,-x_0)$ gives
\[
 N'_{01}=0_{3\times7},\qquad
 N'_{02}=\begin{pmatrix}
 0&0&0&0&0&0&0\\-1&0&0&0&0&0&0\\0&0&0&-1&0&0&0
 \end{pmatrix},\qquad
 N'_{12}=\begin{pmatrix}
 1&0&0&0&0&0&0\\0&0&0&0&0&0&0\\0&0&0&0&0&0&0
 \end{pmatrix}.
\]

Order the source tensor basis first by the seven displayed kernel
vectors and then by the old three-dimensional cohomology basis. Order
the target first by $a_1,a_2,a_3$, each followed by the six quotient
coordinates, and then by the three $C$ coordinates. The actual tensor
matrix is
\[
 D_{\mathrm{new}}=
 \begin{pmatrix}
 \sum_{j=0}^2M'_j\otimes X'_j\\
 N'_{01}\otimes Z'_{01}+N'_{02}\otimes Z'_{02}+N'_{12}\otimes Z'_{12}
 \end{pmatrix}
.
\]
\begingroup
\setlength{\arraycolsep}{2.5pt}
\small
\[
 D_{\mathrm{new}}=
\left(\begin{array}{rrrrrrrrrrrrrrrrrrrrr}
0&0&0&1&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0\\
0&0&0&0&1&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0\\
0&0&0&0&0&1&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0\\
0&0&0&0&0&0&0&0&0&0&0&0&1&0&0&0&0&0&0&0&0\\
0&0&0&0&0&0&0&0&0&0&0&0&0&1&0&0&0&0&0&0&0\\
0&0&0&0&0&0&0&0&0&0&0&0&0&0&1&0&0&0&0&0&0\\
0&0&0&0&0&0&1&0&0&0&0&0&0&0&0&0&0&0&0&0&0\\
0&0&0&0&0&0&0&1&0&0&0&0&0&0&0&0&0&0&0&0&0\\
0&0&0&0&0&0&0&0&1&0&0&0&0&0&0&0&0&0&0&0&0\\
0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&1&0&0&0&0&0\\
0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&1&0&0&0&0\\
0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&1&0&0&0\\
0&0&0&0&0&0&0&0&0&1&0&0&0&0&0&0&0&0&0&0&0\\
0&-1&0&0&0&0&0&0&0&0&1&0&0&0&0&0&0&0&0&0&0\\
0&0&-2&0&0&0&0&0&0&0&0&1&0&0&0&0&0&0&0&0&0\\
0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&1&0&0\\
0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&1&0\\
0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&1\\
-1&-1&-1&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0\\
0&-1&-2&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0&0\\
0&0&0&0&0&0&0&0&0&0&-1&-2&0&0&0&0&0&0&0&0&0
\end{array}\right).
\]
\endgroup
The seven column blocks have width $3$. The first eighteen rows are
the $A$-coordinates and the last three are the $C$-coordinates.

Permute the columns into the order
\[
 (4,5,6,13,14,15,7,8,9,16,17,18,10,11,12,19,20,21,1,2,3).
\]
At the level of the seven width-$3$ blocks this is $(2,5,3,6,4,7,1)$,
which has $9$ inversions; hence the permutation of individual columns
has $9\cdot3^2=81$ inversions and sign $-1$. Next perform
$R_{21}\leftarrow R_{21}+R_{14}+2R_{15}$. The upper-left block is $I_{18}$,
the lower-left block is zero, and the lower-right block is
\[
 \begin{pmatrix}-1&-1&-1\\0&-1&-2\\0&-1&-4\end{pmatrix},
\]
whose determinant is $(-1)(4-2)=-2$. Column permutation changes the
original determinant by $-1$, while the row operation preserves it.
Therefore $\det D_{\mathrm{new}}=2=\det D_{\mathrm{old}}$.

\end{document}